\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=150mm,textheight=228mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{tikz-cd}
\usetikzlibrary{calc,fit,arrows.meta}
\tikzset{cgtip/.tip={Triangle[length=2.2pt,width=3pt]},>=cgtip}
\tikzcdset{arrow style=tikz,diagrams={>=cgtip}}
\usepackage{enumitem}
\setlist{itemsep=0.5pt,topsep=2pt,parsep=0pt}
\setlist[enumerate]{font=\upshape}
\makeatletter\@beginparpenalty=\@M\makeatother
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{1.3\linespacing\@plus.5\linespacing}{.8\linespacing}{\normalfont\Large\bfseries\def\@secnumfont{\bfseries}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{.7\linespacing\@plus.3\linespacing}{.3\linespacing}{\normalfont\large\bfseries\def\@secnumfont{\bfseries}}}
\def\l@section{\@tocline{1}{0pt}{0pt}{}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{1.5pc}{5pc}{}}
\makeatother
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{placeins}
\usepackage{multicol}
\usepackage{float}

\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor={blue!50!black},citecolor={green!40!black},urlcolor={blue!50!black}]{hyperref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{construction}[theorem]{Construction}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cat}[1]{\mathscr{#1}}
\newcommand{\dbl}[1]{\mathbb{#1}}
\newcommand{\Span}{\mathbb{S}\mathrm{pan}}
\newcommand{\Cat}{\mathbf{Cat}}
\newcommand{\CAT}{\mathbf{CAT}}
\newcommand{\sCat}{\mathsf{Cat}}
\newcommand{\Set}{\mathsf{Set}}
\newcommand{\ICat}{\mathsf{ICat}}
\newcommand{\Fib}{\mathsf{Fib}}
\newcommand{\Psd}{\mathsf{Psd}}
\newcommand{\Dbls}{\mathsf{Dbl}_{\mathrm{s}}}
\newcommand{\Dbltwo}{\mathsf{Dbl2Cat}}
\newcommand{\DblFib}{\mathsf{DblFib}}
\newcommand{\DblICat}{\mathsf{DblICat}}
\newcommand{\fSpan}{\mathbf{f}\mathfrak{S}\mathbf{pan}(\mathbf{CAT})^{\Rightarrow}}
\newcommand{\Hom}[1]{\mathbf{Hom}_{#1}}
\newcommand{\HH}[1]{\mathbf H_{#1}}
\newcommand{\HHs}[1]{\mathbf H^{\mathrm s}_{#1}}
\newcommand{\spn}[3]{{}_{#1}#2_{#3}}
\newcommand{\Lin}{\Lambda}
\newcommand{\yu}{\mathrm{y}}
\DeclareMathOperator{\src}{src}
\DeclareMathOperator{\tgt}{tgt}
\newcommand{\op}{\mathrm{op}}
\newcommand{\EM}{\mathbf{EM}}
\newcommand{\Kl}{\mathbb{K}\mathrm{l}}
\newcommand{\coKl}{\mathrm{co}\mathbb{K}\mathrm{l}}
\newcommand{\Mon}{\mathbf{Mon}}
\newcommand{\List}{\mathrm{List}}
\newcommand{\lcat}{\mathbin{+\mkern-5mu+}}
\newcommand{\lto}{\mathrel{\ooalign{\hfil$\mapstochar\mkern4mu$\hfil\cr$\to$\cr}}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\inj}{\mathrm{in}}
\newcommand{\Para}{\mathbb{P}\mathrm{ara}}
\newcommand{\sq}{\mathbin{;}}
\newcommand{\semiglyph}[1]{\tikz[baseline=-0.3ex,line join=round,x=1ex,y=1ex]{%
  \path[#1] (0,0.78) circle (0.3);
  \path[#1] (0.32,0.0) arc (0:180:0.32) .. controls (-0.32,-0.24) and (-0.08,-0.3) .. (-0.02,-0.3)
     .. controls (-0.02,-0.52) and (-0.14,-0.76) .. (-0.36,-0.95)
     .. controls (0.08,-0.84) and (0.32,-0.5) .. (0.32,0.0) -- cycle;}}
\newcommand{\wsemi}{\mathbin{\text{\semiglyph{fill=white,draw=black,line width=0.35pt}}}}
\newcommand{\wsemiord}{\mathord{\text{\semiglyph{fill=white,draw=black,line width=0.35pt}}}}
\newcommand{\kcomp}{\mathbin{\tikz[baseline=-0.3ex,line join=round,x=1ex,y=1ex]{\path[fill=white,draw=black,line width=0.35pt] (0,0.78) circle (0.3);\path[fill=black] (0.32,0.0) arc (0:180:0.32) .. controls (-0.32,-0.24) and (-0.08,-0.3) .. (-0.02,-0.3) .. controls (-0.02,-0.52) and (-0.14,-0.76) .. (-0.36,-0.95) .. controls (0.08,-0.84) and (0.32,-0.5) .. (0.32,0.0) -- cycle;}}}
\makeatletter\g@addto@macro\normalsize{\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}}\makeatother
\input{bbint}
\DeclareRobustCommand{\stfill}[1]{\raisebox{0.12ex}{\setlength{\fboxsep}{1.15pt}\colorbox{black}{\makebox[1.25ex]{\normalfont\sffamily\scriptsize\bfseries\color{white}#1}}}}
\DeclareRobustCommand{\stK}{\stfill{K}}
\DeclareRobustCommand{\lv}[1]{\textup{\raisebox{0.05ex}{\setlength{\fboxsep}{0.9pt}\setlength{\fboxrule}{0.4pt}\fbox{\normalfont\sffamily\scriptsize L#1}}}}
\DeclareRobustCommand{\lvb}[2]{\lv{#1\,$\to$\,#2}}

\tikzset{
  sd/.style={x=0.5cm,y=0.5cm,line width=0.8pt,baseline={#1*0.5cm-0.25em}},
  dotn/.style={circle,fill=black,inner sep=0pt,minimum size=4.2pt},
  boxn/.style={draw,rectangle,inner sep=0pt,line width=0.6pt,fill=white},
  lab/.style={font=\scriptsize,inner sep=1pt,text height=1.5ex,text depth=0.35ex}
}
\newcommand{\sdlab}[2]{\node[lab,anchor=south] at (#1,0) {$#2$};}
\newcommand{\sdwire}[1]{\tikz[sd=-1.2]{\draw (0,0) -- (0,-2.4); \sdlab{0}{#1}}}
\newcommand{\sdmul}{\tikz[sd=-1.2]{
  \coordinate (m) at (0.5,-1.2);
  \draw (0,0) to[out=-90,in=120] (m);
  \draw (1,0) to[out=-90,in=60] (m);
  \draw (m) -- (0.5,-2.4);
  \node[dotn] at (m) {};
  \sdlab{0}{P}\sdlab{1}{Q}}}
\newcommand{\sdunit}{\tikz[sd=-1.2]{
  \coordinate (u) at (0,-1.2);
  \draw (u) -- (0,-2.4);
  \node[dotn,label={[lab]right:$\eta$}] at (u) {};}}
\tikzset{tel/.style={fill=black,fill opacity=0.1,draw=none},teledge/.style={draw=black!55,line width=0.3pt}}
\newcommand{\telband}[4]{\path[tel] (#1,#3) rectangle (#2,#4); \draw[teledge] (#1,#3) -- (#1,#4); \draw[teledge] (#2,#3) -- (#2,#4);}
\tikzset{spl/.style={line width=0.55pt},spid/.style={double,double distance=1.1pt,line width=0.3pt,shorten <=1.8pt,shorten >=1.8pt},sptc/.style={double,double distance=1.1pt,line width=0.35pt,-{Implies[length=2pt]}},spap/.style={circle,fill=black,inner sep=0pt,minimum size=2.6pt},spft/.style={circle,fill=white,draw,line width=0.5pt,inner sep=0pt,minimum size=2.6pt},spstg/.style={fill=black!14}}
\newcommand{\spanpyr}[3]{%
 \foreach \j in {0,...,#1} {\pgfmathtruncatemacro\m{#1-\j}\foreach \i in {0,...,\m} \coordinate (P-\j-\i) at ({\i+\j/2},{#2*\j});}%
 \pgfmathtruncatemacro\nn{#1-1}%
 \ifnum#3=1 \foreach \i in {0,...,\nn} {\pgfmathtruncatemacro\ii{\i+1}\fill[spstg] (P-0-\i)--(P-1-\i)--(P-0-\ii)--cycle; \draw[spid] (P-0-\i)--(P-0-\ii);}\fi
 \foreach \j in {1,...,#1} {\pgfmathtruncatemacro\m{#1-\j}\pgfmathtruncatemacro\jj{\j-1}\foreach \i in {0,...,\m} {\pgfmathtruncatemacro\ii{\i+1}\draw[spl] (P-\jj-\i)--(P-\j-\i)--(P-\jj-\ii);}}%
 \foreach \j in {1,...,#1} {\pgfmathtruncatemacro\m{#1-\j}\foreach \i in {0,...,\m} \node[spap] at (P-\j-\i) {};}%
 \foreach \i in {0,...,#1} \node[spft] at (P-0-\i) {};}
\newcommand{\spantri}[4]{\coordinate (T) at ({#1+#2/2},{#2*#3});%
 \ifnum#4=1 \fill[spstg] (#1,0)--(T)--({#1+#2},0)--cycle; \draw[spid] (#1,0)--({#1+#2},0);\fi
 \draw[spl] (#1,0)--(T)--({#1+#2},0); \node[spap] at (T) {}; \node[spft] at (#1,0) {}; \node[spft] at ({#1+#2},0) {};}
\newcommand{\telopen}[4]{\telband{#1}{#2}{#3}{#4}\draw[teledge] (#1,#3) -- (#2,#3);}
\newcommand{\sdboxzero}{\tikz[sd=-1.2]{
  \telopen{-0.4}{0.4}{-0.3}{-0.8}
  \node[boxn,fit={(-0.4,-0.8) (0.4,-1.6)}] (b) {}; \node at (b.center) {$a$};
  \draw (b.south) -- (0,-2.4);}}
\newcommand{\sdboxone}{\tikz[sd=-1.2]{
  \telopen{-0.4}{0.4}{-0.3}{-0.8}
  \node[boxn,fit={(-0.4,-0.8) (0.4,-1.6)}] (b) {}; \node at (b.center) {$a$};
  \draw (0,0) -- (b.north); \draw (b.south) -- (0,-2.4);
  \sdlab{0}{P}}}
\newcommand{\sdboxtwo}{\tikz[sd=-1.2]{
  \telopen{-0.4}{1.4}{-0.3}{-0.8}
  \node[boxn,fit={(-0.4,-0.8) (1.4,-1.6)}] (b) {}; \node at (b.center) {$a$};
  \foreach \x in {0,1} \draw (\x,0) -- (b.north -| \x,0);
  \draw (b.south) -- (0.5,-2.4);
  \sdlab{0}{P}\sdlab{1}{Q}}}
\title{Double Telescopes}
\author{Kotaro Kamiya}
\date{November 2026}

\begin{document}

\begin{abstract}
A double telescope is a list of doubly indexed categories in spans, each over the total double category of the previous ones. This paper shows that doubly indexed categories in spans form a contextad whose lists are the double telescopes. To this end it relates three constructions on a span with a fibred left leg: the linear functor of spans, which is the Grothendieck construction; the list monad, the classical free-monoid monad, which concatenates lists; and contextads, pseudomonoids of such spans, which compose them. The linear functor sends a contextad whose families form a split fibration to a pseudomonad whose Kleisli arrows are the contextful arrows, the lists to the free monad, and composition to its iterated multiplication. For indexed categories the lists are the telescopes, and for doubly indexed categories in spans they are the double telescopes. Two applications follow: the parameters of a composite of contextful arrows form a double telescope, and the double telescopes of a class of doubly indexed categories are the sources of the cells of a virtual double category, which is representable exactly when the class is closed under dependent sums.
\end{abstract}

\maketitle
\vfill
\begin{center}
\begin{tikzpicture}[x=8.6mm,y=8.6mm,
 lb/.style={font=\scriptsize,inner sep=1pt},
 mb/.style={draw=black!70,rounded corners=2pt,font=\footnotesize,align=center,fill=black!4,inner sep=3.5pt,text width=47mm,minimum height=10mm},
 mp/.style={->,thick,shorten <=2mm,shorten >=2mm}]
\def\h{0.866}
\begin{scope}[shift={(4.85,5.0)},scale=1.3]
 \spantri{0}{1}{\h}{0} \node[lb,above=2pt] at (T) {$\cat N$}; \node[lb,below=2pt] at (0,0) {$\cat C$}; \node[lb,below=2pt] at (1,0) {$\cat C$};
 \node[lb,left=1pt] at (0.25,0.43) {$p$}; \node[lb,right=1pt] at (0.75,0.43) {$\odot$};
\end{scope}
\node[mb] at (5.5,7.75) {\textbf{Span of a contextad} $\spn{p}{\cat N}{\odot}$\\ linear functor $\Lin_{\cat N}(q)=\cat N\ltimes q$};
\begin{scope}[shift={(0,0)}]
 \spanpyr{3}{\h}{0} \node[lb,above=2pt] at (P-3-0) {$\cat N^{\ltimes3}$};
\end{scope}
\node[mb,fill=black!16,anchor=north] at (1.5,-0.47) {\textbf{Lists} $\cat N^{*}$\\ free monad $\coprod_n\Lin_{\cat N}^n$ under $\Lin$};
\begin{scope}[shift={(6.6,0)}]
 \spanpyr{2}{\h}{0} \node[lb,above=2pt] at (P-2-0) {$\cat N^{\ltimes2}$};
 \draw[mp] (2.05,0.75)--node[lb,above]{$\otimes$}(3.25,0.75);
 \begin{scope}[shift={(3.3,0)}] \spantri{0}{2}{\h}{0} \node[lb,above=2pt] at (T) {$\cat N$}; \end{scope}
\end{scope}
\node[mb,fill=black!16,anchor=north] at (9.25,-0.47) {\textbf{Contextad} $(\spn{p}{\cat N}{\odot},\one,\otimes)$\\ composes families by $\otimes$, under $\Lin$ a pseudomonad};
\draw[mp] (4.5,5.2)--node[lb,above left]{concatenate, free}(2.3,3.4);
\draw[mp] (6.8,5.2)--node[lb,above right]{compose, $\otimes$}(9.05,2.7);
\draw[->,thick,shorten <=2mm,shorten >=2mm] (3.3,1.1)--node[lb,above]{$\mu^{(n)}$, iterated $\otimes$}node[lb,below]{$\coprod_n\mathord{\otimes}^{(n)}$}(6.3,1.1);
\end{tikzpicture}

{\footnotesize The three constructions and their edges (Table~\ref{tab:edges}) for the span of families $\spn{p}{\cat N}{\odot}$ of a contextad, with pasting diagrams of spans in $\CAT$ read as in Table~\ref{tab:diag}.}
\end{center}
\vfill

\clearpage
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\begin{figure}[h!]\centering
\begin{tikzpicture}[x=9.5mm,y=9.5mm,
 box/.style={draw=black!70,rounded corners=2pt,font=\footnotesize,align=center,fill=white,text width=33mm,minimum height=9mm,inner sep=2.5pt},
 thk/.style={box,very thick},
 band/.style={fill=black!5,draw=none,rounded corners=2pt},
 lab/.style={font=\scriptsize,text=black!60,anchor=north east},
 dep/.style={->,thick,rounded corners=3pt}]
 \fill[band] (-7.3,0.9) rectangle (7.3,-3.0);
 \fill[band] (-7.3,-3.5) rectangle (7.3,-5.6);
 \fill[band] (-7.3,-6.1) rectangle (7.3,-10.5);
 \node[lab] at (7.25,0.85) {\S\ref*{sec:prelim}};
 \node[lab] at (7.25,-3.55) {\S\ref*{sec:main}};
 \node[lab] at (7.25,-6.15) {\S\ref*{sec:examples}};
 \node[box] (spn) at (-4.5,0) {Fibred spans\\Def.~\ref{def:endospan}};
 \node[box] (ctd) at (0,0) {Contextads\\Def.~\ref{def:ctxd}};
 \node[box] (ctx) at (4.5,0) {Contextful arrows\\Def.~\ref{def:ctx}};
 \node[box] (lin) at (-4.5,-2) {Linear functor $\Lin$\\Constr.~\ref{cons:gext}, Prop.~\ref{prop:gext}};
 \node[box] (psm) at (0,-2) {Pseudomonad of a contextad\\Prop.~\ref{prop:grmonad}};
 \node[box] (two) at (4.5,-2) {The two faces\\Prop.~\ref{prop:twofaces}};
 \node[box] (lst) at (-4.5,-4.55) {List monad\\Lem.~\ref{lem:tuples}, Def.~\ref{def:telemonad}};
 \node[box] (alg) at (0,-4.55) {Algebras of the list monad\\Cor.~\ref{cor:alg}};
 \node[thk] (tri) at (4.5,-4.55) {The triangle\\Thm.~\ref{thm:A}};
 \node[box] (fam) at (-4.5,-7.15) {Families\\Ex.~\ref{ex:split}, Lem.~\ref{lem:int}};
 \node[thk] (brg) at (0,-7.15) {The contextad of double telescopes\\Thm.~\ref{thm:bridge}};
 \node[box] (dfm) at (4.5,-7.15) {Double families\\Def.~\ref{def:ldp}, Constr.~\ref{cons:gr}};
 \node[box] (dtl) at (-4.5,-9.45) {Double telescopes\\Def.~\ref{def:dbltel}};
 \node[box] (fln) at (0,-9.45) {Parameters of composites\\Cor.~\ref{cor:dblarrows}, Ex.~\ref{ex:para}};
 \node[box] (vrt) at (4.5,-9.45) {Restricted double telescopes\\Prop.~\ref{prop:virtual}, Ex.~\ref{ex:cover}};
 \draw[dep] (spn) -- (lin);
 \draw[dep] (ctd) -- (psm);
 \draw[dep] (lin) -- (psm);
 \draw[dep] (ctx) -- (two);
 \draw[dep] (psm) -- (two);
 \draw[dep] (spn.west) -| (-6.9,-4.55) -- (lst.west);
 \draw[dep] (lst) -- (alg);
 \draw[dep] (alg) -- (tri);
 \draw[dep] (two) -- (tri);
 \draw[dep] (tri.south) |- (-6.9,-5.85) |- (dtl.west);
 \draw[dep] (-6.9,-7.15) -- (fam.west);
 \draw[dep] (fam) -- (brg);
 \draw[dep] (dfm) -- (brg);
 \draw[dep] (brg.south) |- (-4.5,-8.35) -- (dtl.north);
 \draw[dep] (dtl) -- (fln);
 \draw[dep] (fln) -- (vrt);
\end{tikzpicture}
\caption{The dependencies among the main definitions and results. An arrow means that its target uses or applies its source, and arrows implied by composition are omitted. The bands are Sections~\ref{sec:prelim}, \ref{sec:main} and~\ref{sec:examples}, and thick boxes are the theorems.}\label{fig:map}
\end{figure}
\FloatBarrier

\clearpage

\section{Introduction}

A double telescope is a list of doubly indexed categories in spans~\cite{CLPS22}, each over the total double category of the previous ones, as a telescope is a list of indexed categories, each over the total category of the previous ones. This paper defines double telescopes and their contextad. To this end it relates three constructions on the lists of a span with a fibred left leg through the Grothendieck construction, and applies them to indexed categories, whose lists are the telescopes, and to doubly indexed categories in spans, whose lists are the double telescopes.

The Grothendieck construction works at several levels at once, and Table~\ref{tab:levels} keeps them apart for families, for double families and in general. Spans with a fibred left leg, the list monad and contextads live in the hom 2-categories $\HH{\cat C}$ of the 3-category $\fSpan$ of Capucci and Myers~\cite{CM24}. Every definition, result and figure below carries its level, such as \lv{1}, and a passage between two levels carries both, such as \lvb{2}{1}. Figure~\ref{fig:four} draws one list at levels 2 to 0. The label \stK\ marks a known construction.

\begin{table}[htb]\centering\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{17mm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{27mm}@{}}
\toprule
Level & Families, $\cat C=\sCat$ & Double families, $\cat C=\Dbls$ & General, any $\cat C$\\
\midrule
\lv{0} objects & family $F\colon\cat B^{\op}\to\Cat$, its fibres $F(b)$ at $b\in\cat B$; unit: terminal; sum $(F\wsemi G)(b)=\Sigma_{x\in F(b)}G(b,x)$; fibration $\int F\colon\cat B\odot F\to\cat B$; telescopes (Ex.~\ref{ex:split}, Rem.~\ref{rem:fib}) & double family $\dbl F$, its fibres $\dbl F(b)$, $\dbl F(m)$ at objects and loose morphisms of $\dbl B$ (Def.~\ref{def:ldp}); unit: terminal; sum~\eqref{eq:flat}; double fibration $\bbint\dbl F$; double telescopes (Def.~\ref{def:dbltel}) & $F\in\cat N_B$, lists (Def.~\ref{def:tele})\\
\lv{1} categories & $\ICat=\mathrm{dom}\int_{\sCat}\Psd((-)^{\op},\Cat)$, split over $\sCat$ & $\DblICat$, split over $\Dbls$ (Sec.~\ref{sec:dblmain}) & families $p\colon\cat N\to\cat C$, split\\
\lv{2} 2-categories & the contextad $\ICat$ in $\HH{\sCat}$, $(-)^{*}$, $\Lin$, $\Kl$, $\coKl$; Thm.~\ref{thm:A} & the contextad of double telescopes $\DblICat$ in $\HH{\Dbls}$; Thm.~\ref{thm:bridge}; $\coKl(\wsemi)$, Cor.~\ref{cor:dblarrows}; $\coKl_{\cat K}$, Prop.~\ref{prop:virtual} & $(\spn{p}{\cat N}{\odot},\one,\otimes)$ in $\HH{\cat C}$; Thm.~\ref{thm:A}\\
\lv{3} 3-categories & \multicolumn{3}{l}{the 3-category $\fSpan$ of fibred spans and its composition $\ltimes$}\\
\bottomrule
\end{tabularx}
\caption{The four levels of the two examples and the general setting.}\label{tab:levels}
\end{table}

\begin{figure}[htb]\centering
\begin{minipage}[b]{0.48\linewidth}\centering
{\footnotesize\bfseries 2}\quad$\Lin_{\cat N}^3\xRightarrow{\ \mu^{(3)}\ }\Lin_{\cat N}$\par\bigskip
{\footnotesize\bfseries 1}\quad\begin{tikzpicture}[x=9.5mm,y=9.5mm,baseline=(current bounding box.center),sm/.style={font=\scriptsize,inner sep=0.8pt}]
 \def\h{0.866}
 \spanpyr{3}{\h}{0}
 \draw[line width=1.6pt,black!55] (P-0-0)--(P-1-0)--(P-2-0)--(P-3-0);
 \foreach \j/\m in {1/2,2/1,3/0} \foreach \i in {0,...,\m} \node[spap] at (P-\j-\i) {};
 \foreach \i in {0,...,3} \node[spft] at (P-0-\i) {};
 \node[sm,above=2pt] at (P-3-0) {$\cat N^{\ltimes3}$}; \node[sm,left=2pt] at (P-2-0) {$\cat N^{\ltimes2}$}; \node[sm,left=2pt] at (P-1-0) {$\cat N$};
 \foreach \i in {0,...,3} \node[sm,below=2pt] at (\i,0) {$\cat C$};
 \node[sm,left=2pt] at (0.25,0.43) {$p$}; \node[sm,right=2pt] at (2.75,0.43) {$\odot$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[b]{0.48\linewidth}\centering
{\footnotesize\bfseries 0}\quad\begin{tikzpicture}[x=14mm,y=10mm,baseline=(current bounding box.center),sm/.style={font=\scriptsize,inner sep=0.8pt}]
 \foreach \k/\lab in {0/B,1/F_0,2/F_1,3/F_2} {\draw[black!45] (\k,0) ellipse (0.3 and 0.5); \node[sm,below=1pt] at (\k,-0.5) {$\lab$};}
 \foreach \k/\e in {0/b,1/x_0,2/x_1,3/x_2} {\node[spap] (e\k) at (\k,-0.12) {}; \node[sm,above=4pt] at (\k,-0.12) {$\e$};}
 \foreach \k/\kk in {1/0,2/1,3/2} \draw[->,shorten <=2pt,shorten >=2pt] (e\k)--(e\kk);
\end{tikzpicture}
\end{minipage}
\caption{\lvb{2}{0} One list $T=(B\mid F_0,F_1,F_2)$ of a contextad $\cat N$ at levels 2 to 0 of Table~\ref{tab:levels}. At level~2, $\mu^{(3)}$ composes $T$ into $F_0\otimes(F_1\otimes F_2)$ (Theorem~\ref{thm:A}(iii)). At level~1, $\cat N^{\ltimes3}\cong\mathrm{dom}\int_{\cat C}\Lin_{\cat N}^3(1)$ (Theorem~\ref{thm:A}(i)), whose thick left edge consists of split fibrations forgetting the last family (Lemma~\ref{lem:tuples}(ii)), and $T$ lies in its fibre at $B$. At level~0, for $\cat C=\sCat$, the objects of the last base $B^{(3)}$ of $T$ are the dependent tuples $(b,x_0,x_1,x_2)$ with $x_i\in F_i(b,x_0,\dots,x_{i-1})$.}\label{fig:four}
\end{figure}

The \emph{list monad} $(-)^{*}$ is the free-monoid 2-monad on spans $\cat C\xleftarrow{p}\cat M\xrightarrow{\odot}\cat C$, written $\spn{p}{\cat M}{\odot}$. It is to spans what the list monad $\List$ is to sets, and so it concatenates lists but never composes them, while composing is the structure map of an algebra. A \emph{contextad} $(\spn{p}{\cat N}{\odot},\one,\otimes)$ of Capucci and Myers is a dependently graded comonad on $\cat C$~\cite{CM24}, and the \emph{linear functor} $\Lin$ sends a span with split left leg to an endo-2-functor $\Lin_{\cat N}$ of $[\cat C^{\op},\CAT]$. Table~\ref{tab:edges} lists the three vertices and the three edges of the triangle of page~1, which Theorem~\ref{thm:A} proves at level~2.

\begin{table}[htb]\centering\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{40mm}>{\raggedright\arraybackslash}X@{}}
\toprule
 & \lvb{2}{1} Theorem~\ref{thm:A}\\
\midrule
Grothendieck construction & linear functor $\Lin_{\cat N}(q)=\cat N\ltimes q$\\
List monad & $\cat N^{*}=\coprod_n\cat N^{\ltimes n}$, concatenates\\
Contextad & $\cat N$ with $\one$ and $\otimes$, composes\\
\midrule
Grothendieck--list & $\Lin_{\cat N^{*}}\cong\coprod_n\Lin_{\cat N}^n$, the free monad\\
Grothendieck--contextad & the pseudomonad $\Lin_{\cat N}$, $\Kl(\Lin_{\cat N})\simeq\coKl(\cat N)$\\
List--contextad & $\coprod_n\mu^{(n)}$ and $\coprod_n\mathord{\otimes}^{(n)}\colon\cat N^{*}\to\cat N$, which restricts to $\one$ and $\otimes$\\
\bottomrule
\end{tabularx}
\caption{The triangle of the Grothendieck construction, the list monad and contextads: its vertices and edges.}\label{tab:edges}
\end{table}

The Grothendieck--contextad edge has two faces, the Kleisli arrows of $\Lin$ and the \emph{contextful arrows} $(F,f)\colon B\lto B'$ of a family $F$ on $B$ and any morphism $f\colon B\odot F\to B'$, which agree by Yoneda (Proposition~\ref{prop:twofaces}).

Sections~\ref{sec:dic}--\ref{sec:dblmain} show that the whole triangle holds for double categories, where the families are doubly indexed categories in spans that are neither discrete nor valued in sets. Theorem~\ref{thm:A} asks only for a contextad whose families form a split fibration, and Theorem~\ref{thm:bridge} builds one at level~2 from formulas at level~0, the contextad of double telescopes, whose lists are the double telescopes. All three edges of Theorem~\ref{thm:A} therefore hold for double telescopes. \stK\ \emph{Construction.} A double telescope is a tower of double Grothendieck constructions~\eqref{eq:dbltel}, whose dependent sums are tuples in the loose direction as in the tight one.

Sections~\ref{sec:dblarrows} and~\ref{sec:virtual} apply double telescopes. The parameters of a composite of contextful arrows of this contextad, strict double functors with parameters in double families, form a double telescope (Corollary~\ref{cor:dblarrows}). The double telescopes of a class of double families that contains the terminal ones and is closed under base change are the sources of the cells of a virtual double category, which is representable exactly when the class is closed under dependent sums (Proposition~\ref{prop:virtual}); bounded double coverings are not (Example~\ref{ex:cover}).

Table~\ref{tab:prior} sets the paper against the literature. Spans and the list monad need only strict pullbacks, as in a paradise of Capucci and Myers~\cite[Def.~2.3]{CM24}, whereas the fibred left legs serve the contextads, whose right-colax maps compose along chosen lifts~\cite[Sec.~1.3]{CM24}; on the indexed side the chosen lift is $(u,\id)\colon u^*F\to F$ with $u^*F=u^{\op}\sq F$, and so the paper speaks of base change (Lemma~\ref{lem:bc}).

\begin{table}[htb]\centering\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{24mm}>{\raggedright\arraybackslash\hsize=1.2\hsize}X>{\raggedright\arraybackslash\hsize=.8\hsize}X@{}}
\toprule
 & Known & Here\\
\midrule
Free monoids & coproducts of powers~\cite[Thm.~23.4]{Kel80}; in endo-spans, free internal categories~\cite[Sec.~5]{Lac10}; monoids monadic by Beck & $(-)^{*}$ on spans with a fibred left leg (Def.~\ref{def:telemonad})\\
Kleisli and coKleisli & from a polynomial monad to its contextad, sketched for parametric right adjoints~\cite[Thm.~A.4, Rem.~A.5]{CM24} & from a contextad to $\Lin_{\cat N}$, which runs opposite to the one stated by Capucci and Myers, on representables by Yoneda (Prop.~\ref{prop:twofaces})\\
Linear functor & $\Sigma_p\odot^*$ of a span~\cite[Thm.~4.1.4]{Web15}, Street's 2-monads of fibrations~\cite[Prop.~4.2.3]{Web15} & its action on right-colax maps (Lemma~\ref{lem:colax})\\
Unit and sums & discrete: the polynomial of a natural model is a pseudomonad~\cite[Thm.~4.1(a)]{AN18}; composing with a span adds sums~\cite[Prop.~1.33]{vG15} & split families that need not be discrete (Prop.~\ref{prop:grmonad})\\
Lists and telescopes & de Bruijn~\cite{dB91}; pyramids of spans by the Segal condition~\cite[Def.~3.3]{Bar14}, \cite[Def.~5.5]{Hau18}; telescopes of presheaves as contexts, collapsed by $\Sigma$ into one presheaf, an equivalence~\cite[Thms.~2.1, 3.2]{Pal16} & the free monad on $\Lin_{\cat N}$ (Thm.~\ref{thm:A}(i))\\
Double families & $\bbint\colon\Dbltwo(\dbl B^{\op},\Span(\Cat))\simeq\DblFib(\dbl B)$~\cite{CLPS22}; pseudonatural in the base for discrete double fibrations~\cite[Thm.~6.2.1]{FM24}; contextful arrows on one double category~\cite[Def.~7.10]{CM24}, Para under a horizontal action~\cite[Sec.~7]{Fem25} & the contextad of double telescopes (Thm.~\ref{thm:bridge}); the parameters of its composite contextful arrows form double telescopes (Cor.~\ref{cor:dblarrows})\\
Virtual double categories & discrete fibrations, an equipment when they compose~\cite[Ex.~B.14]{CS10}; split two-sided 2-fibrations~\cite{Kou26} & restricted double telescopes (Prop.~\ref{prop:virtual})\\
\bottomrule
\end{tabularx}
\caption{The literature and this paper.}\label{tab:prior}
\end{table}

The reader is assumed to know 2-monads~\cite{BKP89}, pseudomonads~\cite{Lac00}, double categories and double fibrations. Section~\ref{sec:prelim} recalls fibred spans, contextads, contextful arrows and the linear functor. Section~\ref{sec:main} builds the list monad and proves Theorem~\ref{thm:A}. Section~\ref{sec:examples} applies it to families, whose lists are the telescopes (Section~\ref{sec:families}), and to double families, whose lists are the double telescopes, and builds their contextad (Sections~\ref{sec:dic}--\ref{sec:dblmain}), and it applies double telescopes to contextful arrows and to virtual double categories (Sections~\ref{sec:dblarrows} and~\ref{sec:virtual}). The appendix recalls the conventions, the diagram calculi of Table~\ref{tab:diag}, fibrations and the double-categorical definitions.
\FloatBarrier

\section{Preliminaries}\label{sec:prelim}

\subsection{Fibred spans}\label{sec:fspan}

This subsection works at levels~3 and~2 over a fixed category $\cat C$. Spans on $\cat C$ compose by $\ltimes$.

\begin{definition}[Fibred spans~\lvb{3}{2}, {\cite[Def.~3.10]{CM24}}]\label{def:endospan}
The 3-category $\fSpan$ has categories as 0-cells. Its hom 2-category $\HH{\cat C}:=\Hom{\fSpan}(\cat C,\cat C)$ on a category $\cat C$ has the following parts.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Objects.} The spans $\cat C\xleftarrow{p}\cat M\xrightarrow{\odot}\cat C$ of categories whose left leg $p$ is a cloven fibration. Such a span is written $\spn{p}{\cat M}{\odot}$, or $\cat M$ when its legs are understood. The fibre of $p$ at $A\in\cat C$ is $\cat M_A$, and the right leg gives $A\odot P:=\odot(P)$ for $P\in\cat M_A$.
\item \emph{1-cells.} The right-colax maps $(k,\varphi)\colon\cat M\to\cat M'$ of a functor $k$ with $k\sq p'=p$ and a natural $\varphi\colon k\sq\odot'\Rightarrow\odot$ with components $\varphi_P\colon A\odot'k(P)\to A\odot P$. The map is \emph{strict} when $\varphi$ is the identity, and the strict maps form the sub-2-category $\HHs{\cat C}$.
\item \emph{2-cells.} The natural transformations $\tau\colon k\Rightarrow k'$ with $\tau\sq p'=\id_p$ and $\varphi_P=\odot'(\tau_P)\sq\varphi'_P$.
\item \emph{Composition.} The composite $\cat M\ltimes\cat R$ of spans, which is the strict pullback
\begin{equation}\label{eq:ltimes}
\begin{tikzcd}[column sep=1.6em,row sep=1.2em]
 & & \cat M\ltimes\cat R \arrow[dl] \arrow[dr] & & \\
 & \cat M \arrow[dl,"p_{\cat M}"'] \arrow[dr,"\odot_{\cat M}"] & & \cat R \arrow[dl,"p_{\cat R}"'] \arrow[dr,"\odot_{\cat R}"] & \\
 \cat C & & \cat C & & \cat C
\end{tikzcd}
\end{equation}
with the outer legs, whose left leg is a fibration by Lemmas~\ref{lem:comp} and~\ref{lem:pb}. Hence its objects are the pairs $(P,Q)$ with $A\in\cat C$, $P\in\cat M_A$ and $Q\in\cat R_{A\odot P}$. On strict maps $k$ and $h$ the composite $k\ltimes h$ is induced by $k$ and $h$ between the pullbacks.
\item \emph{Unit.} The span $\cat C\xleftarrow{\id}\cat C\xrightarrow{\id}\cat C$, written $\spn1{\cat C}1$.
\end{enumerate}
\end{definition}

Composing right-colax maps by $\ltimes$ moves the second entry along chosen lifts~\cite[Rem.~2.20, Lemma~3.11]{CM24}. Strict maps need no chosen lifts, and the list monad and its algebras need only them.

\begin{lemma}[Strict maps form a monoidal 2-category~\lv{2}]\label{lem:monoidal}
$(\HHs{\cat C},\ltimes,\spn1{\cat C}1)$ is a monoidal 2-category whose coproducts are those of $\CAT$, and $\ltimes$ preserves them in each variable.
\end{lemma}
\begin{proof}[Sketch]
Strict pullback is the composition of spans of \cite[Thm.~2.17, Lemma~3.11]{CM24}, restricted to strict maps, and its coherence isomorphisms are those of iterated pullbacks. A coproduct of fibrations is a fibration, and pullback in $\CAT$ preserves coproducts.
\end{proof}

A monoid $(\cat M,\eta,\mu)$ in $\HHs{\cat C}$, with $\eta\colon\spn1{\cat C}1\to\cat M$ and $\mu\colon\cat M\ltimes\cat M\to\cat M$, is a strict double category with tight category $\cat C$, loose category $\cat M$, source $p$, target $\odot$, loose units $\eta$ and loose composition $\mu$~\cite[Sec.~1.3]{CM24}, whose source is a fibration.

\subsection{Contextads and contextful arrows}\label{sec:emkl}

This subsection stays at level~2. Let $p\colon\cat N\to\cat C$ be a cloven fibration. \emph{Base change} along $u\colon A\to B$ is the reindexing $u^*\colon\cat N_B\to\cat N_A$ by the chosen lifts $u^*F\to F$ above $u$. These are \emph{cartesian}, and the cleavage may be \emph{normal} or \emph{split} (see \hyperref[sec:fibgloss]{Fibrations} in the appendix), and so a morphism $G\to F$ above $u$ is a unique $\tau\colon G\to u^*F$ in $\cat N_A$ followed by the chosen lift, written $(u,\tau)$; the chosen lift is $(u,\id)$. A functor $k\colon\cat N\to\cat N'$ over $\cat C$ into a cloven fibration $p'$ then has a natural \emph{comparison} $\kappa^k_u\colon u^*\sq k\Rightarrow k\sq u^*$ of functors $\cat N_B\to\cat N'_A$, whose components $\kappa^k_{u,F}\colon k(u^*F)\to u^*(k(F))$ are given by $k(u,\id)=(u,\kappa^k_{u,F})$, and $k$ is \emph{cartesian}, that is, it sends cartesian morphisms to cartesian morphisms, exactly when every comparison is invertible.

\begin{lemma}[Base change~\lv{1}]\label{lem:bc}
Let $\cat N$ and $\cat N'$ be split fibrations over $\cat C$. Then $\cat N\cong\mathrm{dom}\int_{\cat C}\cat N_{(-)}$, where $\cat N_{(-)}\colon\cat C^{\op}\to\CAT$ sends $A$ to the fibre $\cat N_A$, and the functors $\cat N\to\cat N'$ over $\cat C$ that are cartesian are the Grothendieck constructions over $\cat C$ of the pseudonatural transformations $\cat N_{(-)}\Rightarrow\cat N'_{(-)}$.
\end{lemma}
\begin{proof}[Sketch]
This is the Grothendieck construction over $\cat C$ \cite[Thm.~2.3]{MV20}, restricted to split fibrations, with the comparisons $\kappa^k_{u,F}$ as constraints \cite[Sec.~2.1]{MV20}.
\end{proof}

A contextad is a pseudomonoid in $(\HH{\cat C},\ltimes,\spn1{\cat C}1)$ whose unit and multiplication are cartesian~\cite[Def.~3.15]{CM24}, and the paper uses its form as a dependently graded comonad~\cite[Sec.~3.5, Def.~3.26]{CM24}.

\begin{definition}[Contextad~\lv{2}, {\cite[Def.~3.15, 3.26]{CM24}}]\label{def:ctxd}
A \emph{contextad} $(\spn{p}{\cat N}{\odot},\one,\otimes)$ on $\cat C$ has the following parts.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Families.} A cloven fibration $p\colon\cat N\to\cat C$, whose fibre $\cat N_A$ consists of the families at $A\in\cat C$.
\item \emph{Action.} A functor $\odot\colon\cat N\to\cat C$, which sends a family $F$ at $A$ to $A\odot F$.
\item \emph{Counit.} Unit families $\one_A$, given by a functor $\one_{(-)}\colon\cat C\to\cat N$ over $\cat C$ that is cartesian, and a natural $\varepsilon\colon\one_{(-)}\sq\odot\Rightarrow\id_{\cat C}$ with $\varepsilon_A\colon A\odot\one_A\to A$.
\item \emph{Comultiplication.} Composite families $F\otimes G\in\cat N_A$, written $\otimes$ as in \cite[Def.~3.15]{CM24}, for $F\in\cat N_A$ and $G\in\cat N_{A\odot F}$, given by a functor $\otimes\colon\cat N\ltimes\cat N\to\cat N$ over $\cat C$ that is cartesian, and a natural $\delta\colon\otimes\sq\odot\Rightarrow\odot_{\cat N\ltimes\cat N}$ with $\delta_{F,G}\colon A\odot(F\otimes G)\to(A\odot F)\odot G$. Like $\sq$, $\otimes$ composes in diagrammatic order.
\item \emph{Coherence.} Isomorphisms $\lambda_F\colon\one_A\otimes\varepsilon_A^*F\cong F$, $\rho_F\colon F\otimes\one_{A\odot F}\cong F$ and $\alpha_{F,G,H}\colon F\otimes(G\otimes H)\cong(F\otimes G)\otimes\delta_{F,G}^*H$ in $\cat N_A$, natural over $\cat C$, subject to the axioms of~\cite[Def.~3.15, (3.5.2)--(3.5.4)]{CM24}.
\end{enumerate}
It is \emph{strict} when the cleavage is normal and $\varepsilon$, $\delta$, $\lambda$, $\rho$ and $\alpha$ are identities. Like a span, the contextad is written $\cat N$ when its structure is understood.
\end{definition}

A strict contextad $\cat N$ is a monoid in $\HHs{\cat C}$, and hence an algebra of $(-)^{*}$ by Corollary~\ref{cor:alg}.

\begin{definition}[Contextful arrows~\lv{2}, {\cite[Def.~3.17]{CM24}}]\label{def:ctx}
The \emph{coKleisli double category} of a contextad $\cat N$ on $\cat C$ is the pseudo double category $\coKl(\cat N)$ of contextful arrows, whose loose units hold only up to the unitors, and it has the following parts.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Objects and tight morphisms.} Those of $\cat C$.
\item \emph{Loose morphisms.} A loose morphism $A\lto B$ is a \emph{contextful arrow} $(F,f)$ of a family $F\in\cat N_A$ and a morphism $f\colon A\odot F\to B$ of $\cat C$. For families (Section~\ref{sec:families}) $f$ is the right leg of the span $A\leftarrow A\odot F\xrightarrow{f}B$ whose left leg is $\int F$.
\item \emph{Cells.} A cell from $(F,f)\colon A\lto B$ to $(F',f')\colon A'\lto B'$ over $u\colon A\to A'$ and $v\colon B\to B'$ is a $\theta\colon F\to F'$ in $\cat N$ above $u$ with $f\sq v=\odot(\theta)\sq f'$.
\item \emph{Loose composition.} For $(F,f)\colon A\lto B$ and $(G,g)\colon B\lto D$,
\[(F,f)\sq(G,g):=\bigl(F\otimes f^*G,\ \delta_{F,f^*G}\sq\odot(f,\id)\sq g\bigr),\]
where $f^*G$ is the base change of $G$ along $f$ and $\odot(f,\id)\colon(A\odot F)\odot f^*G\to B\odot G$ is the image of its chosen lift. Loose composition is written $\sq$, diagrammatic like every composite here; for families it is the white and black semicolon of Example~\ref{ex:split}.
\item \emph{Loose identities.} $(\one_A,\varepsilon_A)\colon A\lto A$.
\item \emph{Associator and unitors.} The globular cells given by $\alpha$, $\lambda$, $\rho$ and the comparisons of the cartesian functors $\one_{(-)}$ and $\otimes$ with base change, $\kappa^{\one}_u\colon\one_A\to u^*\one_{A'}$ and $\kappa^{\otimes}_{u,(F,G)}\colon u^*F\otimes\odot(u,\id)^*G\to u^*(F\otimes G)$ for $u\colon A\to A'$, together with the coherence isomorphisms $(u\sq v)^*F\cong u^*(v^*F)$ of the cleavage when it is not split.
\end{enumerate}
\end{definition}

Capucci and Myers denote it by $\mathrm{Ctx}(\odot)$ and obtain it as a wreath product.

\subsection{The linear functor}\label{sec:gext}

\begin{construction}[Linear functor~\lv{2}]\label{cons:gext}
Let $[\cat C^{\op},\CAT]$ be the 2-category of functors $\cat C^{\op}\to\CAT$, pseudonatural transformations and modifications, with terminal object $1$ and Yoneda embedding $\yu$. A span $\spn{p}{\cat N}{\odot}$ whose left leg $p$ is a split fibration then has a \emph{linear functor} $\Lin_{\cat N}$, which is the endo-2-functor of $[\cat C^{\op},\CAT]$ with the following parts.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Values.} At $Y\in[\cat C^{\op},\CAT]$ and $B\in\cat C$, the value of $\Lin_{\cat N}$ is the Grothendieck construction over the fibre $\cat N_B$
\[\Lin_{\cat N}(Y)(B)=\Sigma_{F\in\cat N_B}Y(B\odot F),\]
whose objects are the pairs $(F,y)$ of $F\in\cat N_B$ and $y\in Y(B\odot F)$ and whose morphisms $(F,y)\to(F',y')$ are the pairs $(\theta,\bar\theta)$ of $\theta\colon F\to F'$ in $\cat N_B$ and $\bar\theta\colon y\to Y(\odot(\theta))(y')$.
\item \emph{Base change.} Along $u\colon A\to B$, $u^*(F,y)=(u^*F,\ Y(\odot(u,\id))(y))$.
\item \emph{On 1-cells and 2-cells.} A pseudonatural $\psi\colon Y\Rightarrow Y'$ goes to $\Sigma_p\odot^*\psi$, with the constraints of $\psi$, and a modification goes to the identity on the first component.
\end{enumerate}
\end{construction}
$\Lin_{\cat N}$ is restriction along $\odot$ followed by the fibrewise Grothendieck construction along $p$, and this is its indexed form. Along the Grothendieck construction over $\cat C$, which takes $[\cat C^{\op},\CAT]$ to the split fibrations over $\cat C$, it pulls a fibration $q$ back along $\odot$ and composes with $p$, so that $\Lin_{\cat N}(q)=\Sigma_p\odot^*q$. Reading $q\colon\cat Q\to\cat C$ as the span $\cat C\xleftarrow{q}\cat Q\to1$ into the terminal category, this is the composite of spans $\Lin_{\cat N}(q)=\cat N\ltimes q$, the strict pullback of $\odot$ and $q$ with the left leg $p$~\cite[Lemma~3.11]{CM24}. For spans of categories it is the linear 2-functor of~\cite[Thm.~4.1.4]{Web15}, \cite[Ex.~1.7]{GK13}, restricted to split fibrations.

\begin{proposition}[The linear functor is monoidal~\lv{2}]\label{prop:gext}
On spans with split left legs, $\Lin$ has the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Composition.} 2-natural isomorphisms $\Phi^{\Lin}_{\cat M,\cat R}\colon\Lin_{\cat R}\sq\Lin_{\cat M}\Rightarrow\Lin_{\cat M\ltimes\cat R}$ and $\iota^{\Lin}\colon\id\Rightarrow\Lin_{\spn1{\cat C}1}$ that satisfy the coherence of a monoidal functor.
\item \emph{Coproducts.} $\Lin_{\coprod_i\cat N_i}\cong\coprod_i\Lin_{\cat N_i}$, and each $\Lin_{\cat N}$ preserves coproducts.
\end{enumerate}
\end{proposition}
\begin{proof}[Sketch]
In fibred form $\Lin_{\cat N}(q)=\cat N\ltimes q$, so $\Phi^{\Lin}$ and $\iota^{\Lin}$ are the canonical isomorphisms of iterated strict pullbacks \cite[Thm.~2.17]{CM24}, whose left legs stay split by Lemmas~\ref{lem:comp} and~\ref{lem:pb}, and (ii) is Lemma~\ref{lem:monoidal}.
\end{proof}

The linear functor also acts on the right-colax maps of Definition~\ref{def:endospan}(ii) whose functor is cartesian, and this is what turns a contextad into a pseudomonad~\cite[Sec.~1.3.2, Def.~2.16, Lemma~3.11]{CM24}.

\begin{lemma}[The linear functor on right-colax maps~\lv{2}]\label{lem:colax}
Let $\cat N$ and $\cat N'$ have split left legs.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{1-cells.} A right-colax map $(k,\varphi)$ whose functor is cartesian gives a pseudonatural transformation $\Lin_{\cat N}\Rightarrow\Lin_{\cat N'}$ with the components $(F,y)\mapsto(k(F),\ Y(\varphi_F)(y))$.
\item \emph{2-cells.} A 2-cell $\tau\colon(k,\varphi)\Rightarrow(k',\varphi')$ gives a modification between the transformations of $(k,\varphi)$ and $(k',\varphi')$ with the components $(\tau_F,\id)$.
\item \emph{Functoriality.} $\Lin$ preserves the composition of right-colax maps and of 2-cells, and up to $\Phi^{\Lin}$ of Proposition~\ref{prop:gext}(i) it preserves their composites by $\ltimes$.
\end{enumerate}
\end{lemma}
\begin{proof}[Sketch]
Composition of spans acts on right-colax maps by whiskering \cite[Lemma~3.11]{CM24}, which is the stated formula; the constraints are $(\kappa^k_{u,F},\id)$ in $B$ and $(\id,\psi_{\varphi_F})$ in $Y$, and composites are computed componentwise.
\end{proof}

Hence $\Lin$ is a monoidal pseudofunctor from the spans with split left legs and the right-colax maps that are cartesian to the endo-2-functors of $[\cat C^{\op},\CAT]$, pseudonatural transformations and modifications, and it sends $\ltimes$ to composition.

\subsection{The pseudomonad of a contextad}\label{sec:grctx}

\begin{proposition}[The pseudomonad of a contextad~\lv{2}]\label{prop:grmonad}
Let $\cat N$ be a contextad on $\cat C$ whose families form a split fibration.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Unit.} The counit $(\one_{(-)},\varepsilon)$ gives the pseudonatural $\eta\colon\id\Rightarrow\Lin_{\cat N}$ with the components $\eta_Y(y)=(\one_B,\ Y(\varepsilon_B)(y))$ for $y\in Y(B)$.
\item \emph{Multiplication.} The comultiplication $(\otimes,\delta)$ gives the pseudonatural $\mu\colon\Lin_{\cat N}\sq\Lin_{\cat N}\Rightarrow\Lin_{\cat N}$ with the components $\mu_Y(F,(G,y))=(F\otimes G,\ Y(\delta_{F,G})(y))$ for $F\in\cat N_B$, $G\in\cat N_{B\odot F}$ and $y\in Y((B\odot F)\odot G)$.
\item \emph{Pseudomonad.} $(\Lin_{\cat N},\eta,\mu)$ is a pseudomonad on $[\cat C^{\op},\CAT]$, the image of the contextad under $\Lin$. Its associativity and unit constraints are $(\alpha,\id)$, $(\lambda,\id)$ and $(\rho,\id)$.
\item \emph{At $1$.} $\Lin_{\cat N}(1)\cong\cat N_{(-)}$ is the functor of fibres, under which $\eta_1$ is $\one_{(-)}$ and $\mu_1$ is $\otimes$.
\end{enumerate}
\end{proposition}
\begin{proof}[Sketch]
By Proposition~\ref{prop:gext} and Lemma~\ref{lem:colax}, $\Lin$ is a monoidal pseudofunctor, so it sends the contextad, a pseudomonoid in $\HH{\cat C}$ \cite[Def.~3.15]{CM24}, to a pseudomonad: $\eta$ and $\mu$ are the images of $(\one_{(-)},\varepsilon)$ and $(\otimes,\delta)$, and the constraints those of $\alpha$, $\lambda$ and $\rho$. (iv) holds since the Grothendieck construction of the terminal functor is the fibre.
\end{proof}

When $p$ is the identity of $\cat C$, the families are trivial, and each construction of this section reduces to a classical one.
\begin{center}\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{6pt}\setlength{\abovetopsep}{3pt}
\begin{tabular}{@{}lll@{}}
\toprule
 & Contextad $\cat N$ & Comonad $W$, $p=\id_{\cat C}$\\
\midrule
structure & $\odot$, $(\one_{(-)},\varepsilon)$, $(\otimes,\delta)$ & $W$, $\varepsilon$, $\delta$\\
arrows (Def.~\ref{def:ctx}) & $(F,f)$, $f\colon A\odot F\to B$ & coKleisli maps $W(A)\to B$\\
linear functor (Prop.~\ref{prop:grmonad}) & $\Lin_{\cat N}$, $\eta$, $\mu$ & $W^*$, $Y(\varepsilon)$, $Y(\delta)$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}[The two faces~\lv{2}]\label{prop:twofaces}
Let $\cat N$ be a contextad on $\cat C$ whose families form a split fibration, and let $\Kl(\Lin_{\cat N})$ be the Kleisli construction of $\Lin_{\cat N}$ on representables: its loose morphisms $B\lto D$ are the 1-cells $s\colon\yu(B)\Rightarrow\Lin_{\cat N}(\yu(D))$, its cells over $u\colon B\to B'$ and $v\colon D\to D'$ the modifications $s\sq\Lin_{\cat N}(\yu(v))\Rrightarrow\yu(u)\sq s'$, its loose composite $s\sq\Lin_{\cat N}(t)\sq\mu_{\yu(Z)}$ and its loose identities $\eta_{\yu(B)}$. Then $\Kl(\Lin_{\cat N})\simeq\coKl(\cat N)$ by an equivalence that is the identity on objects and tight morphisms and sends $s$ to a contextful arrow $(F,f)$ with $f\colon B\odot F\to D$. A family $F$ is the loose morphism $(F,\id)\colon B\lto B\odot F$, and for a family $G$ at $B\odot F$
\begin{equation}\label{eq:kleisli}
(F,\id)\sq(G,\id)=\bigl(F\otimes G,\ \delta_{F,G}\colon B\odot(F\otimes G)\to(B\odot F)\odot G\bigr).
\end{equation}
\end{proposition}
\begin{proof}[Sketch]
By the 2-Yoneda lemma a 1-cell $\yu(B)\Rightarrow\Lin_{\cat N}(\yu(D))$ is a pair $(F,f)$ with $f\colon B\odot F\to D$. At the generic element, $\mu$ and $\eta$ give the loose composite and identities of Definition~\ref{def:ctx}, and modifications are its cells, as in \cite[Thm.~4.19]{CM24}.
\end{proof}

\section{Lists and the triangle}\label{sec:main}

This section builds the list monad on spans and proves the triangle at level~2 (Theorem~\ref{thm:A}).

\subsection{The list monad}\label{sec:free}

This subsection works at level~2 over a fixed category $\cat C$. The list monad concatenates lists, and its algebras compose them.

\begin{definition}[Powers and lists of a span~\lv{2}]\label{def:tuples}
For a span $\spn{p}{\cat M}{\odot}$ on $\cat C$ and $n\ge0$, the $n$-th power $\cat M^{\ltimes n}$ is the span with the following parts.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Apex.} $\cat M^{\ltimes0}=\cat C$ and $\cat M^{\ltimes(n+1)}=\cat M^{\ltimes n}\ltimes\cat M$.
\item \emph{Lists.} The objects of $\cat M^{\ltimes n}$ are the \emph{lists} $(A\mid P_0,\dots,P_{n-1})$ with $A\in\cat C$ and $P_i\in\cat M_{A\odot P_0\odot\cdots\odot P_{i-1}}$ for $0\le i<n$, where the iterated $\odot$ is bracketed to the left.
\item \emph{Legs.} By pasting of pullbacks, $\cat M^{\ltimes n}$ is the apex of a pyramid of pullbacks, shown for $n=3$,
\begin{equation}\label{eq:pyramid}
\begin{tikzcd}[column sep=1.2em,row sep=1.1em]
 & & & \cat M^{\ltimes3} \arrow[dl] \arrow[dr] & & & \\
 & & \cat M^{\ltimes2} \arrow[dl] \arrow[dr] & & \cat M^{\ltimes2} \arrow[dl] \arrow[dr] & & \\
 & \cat M \arrow[dl,"p"'] \arrow[dr,"\odot"] & & \cat M \arrow[dl,"p"'] \arrow[dr,"\odot"] & & \cat M \arrow[dl,"p"'] \arrow[dr,"\odot"] & \\
 \cat C & & \cat C & & \cat C & & \cat C
\end{tikzcd}
\end{equation}
The legs are the outer edges of the pyramid, and hence for $n\ge1$ the right leg is the projection to the last factor $\cat M$ followed by $\odot$. The pyramid is \emph{cartesian}, the right Kan extension of its bottom row, as for spans under the Segal condition~\cite[Def.~3.3]{Bar14}, \cite[Def.~5.5]{Hau18}; here its pullbacks are the pairs of Definition~\ref{def:endospan}(iv).
\end{enumerate}
\end{definition}

\begin{lemma}[Powers of a span~\lv{2}]\label{lem:tuples}\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Concatenation.} $\cat M^{\ltimes n}\ltimes\cat M^{\ltimes n'}\cong\cat M^{\ltimes(n+n')}$.
\item \emph{Split powers.} If $p$ is a split fibration, then so is each functor $\cat M^{\ltimes(n+1)}\to\cat M^{\ltimes n}$ on the left edge of the pyramid~\eqref{eq:pyramid}, which forgets the last entry of a list. Hence the left leg of $\cat M^{\ltimes n}$, their composite with $p$, is a split fibration, and its base change acts on the entries of a list one after the other.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (i) is the canonical isomorphism of iterated pullbacks. Part (ii) follows from Lemmas~\ref{lem:comp} and~\ref{lem:pb} because $\cat M^{\ltimes(n+1)}=\cat M^{\ltimes n}\ltimes\cat M\to\cat M^{\ltimes n}$ is the pullback of $p$ along the right leg of $\cat M^{\ltimes n}$.
\end{proof}

\begin{proposition}[Free monoids as coproducts of powers~\lv{2}]\label{prop:monad}
Let $(\mathbf V,\boxtimes)$ be a monoidal 2-category with countable coproducts, preserved by $\boxtimes$ in each variable, and let $\Mon(\mathbf V,\boxtimes)$ be the 2-category of monoids in $\mathbf V$, the 1-cells preserving unit and multiplication and the compatible 2-cells.
The forgetful 2-functor $\Mon(\mathbf V,\boxtimes)\to\mathbf V$ has a left 2-adjoint $\mathrm{Fr}$, and the free monoid $\mathrm{Fr}(M)$ is $\coprod_{n\ge0}M^{\boxtimes n}$, with concatenation as multiplication and the injection of $M^{\boxtimes0}$ as unit. When $\mathbf V$ consists of coproduct-preserving endo-2-functors, 2-natural transformations and modifications under composition, the monoids are the 2-monads and $\mathrm{Fr}(M)$ is the \emph{free monad} on $M$.
\end{proposition}
\begin{proof}
The free monoid is Kelly's construction~\cite[Thm.~23.4]{Kel80}, and among the endo-spans of an object it is the free internal category~\cite[Sec.~5]{Lac10}. Its universal property extends to 2-cells. Indeed, a 2-cell out of $\coprod_nM^{\boxtimes n}$ compatible with the multiplication is determined by its restriction $\tau$ along the injection of $M$, and conversely every $\tau$ extends by $\tau^{\boxtimes n}$ on the $n$-th summand. Hence the adjunction is a 2-adjunction.
\end{proof}

\begin{definition}[List monad~\lv{2}]\label{def:telemonad}
The \emph{list monad} $((-)^{*},\inj_1,\lcat)$ is the 2-monad on $\HHs{\cat C}$ of the 2-adjunction of Proposition~\ref{prop:monad} for $(\HHs{\cat C},\ltimes)$, and it consists of the following.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Objects.} $\cat M^{*}=\coprod_{n\ge0}\cat M^{\ltimes n}$ for $\spn{p}{\cat M}{\odot}$, with the legs of the summands, which is also called the Kleene star of $\cat M$.
\item \emph{1-cells and 2-cells.} $k^{*}=\coprod_nk^{\ltimes n}$ and $\tau^{*}=\coprod_n\tau^{\ltimes n}$.
\item \emph{Unit.} The 2-natural $\inj_1\colon\id\Rightarrow(-)^{*}$, whose component is the coproduct injection $\inj_1\colon\cat M=\cat M^{\ltimes1}\to\cat M^{*}$ among the $\inj_n\colon\cat M^{\ltimes n}\to\cat M^{*}$.
\item \emph{Multiplication.} The 2-natural $\lcat\colon(-)^{*}\sq(-)^{*}\Rightarrow(-)^{*}$, whose component $\lcat\colon\cat M^{**}\to\cat M^{*}$ is the coproduct of the concatenation isomorphisms $\cat M^{\ltimes n_1}\ltimes\cdots\ltimes\cat M^{\ltimes n_r}\cong\cat M^{\ltimes(n_1+\cdots+n_r)}$ of Lemma~\ref{lem:tuples}(i), whose domains are the summands of $\cat M^{**}$ by Lemma~\ref{lem:monoidal}. It concatenates lists of lists and never composes them.
\end{enumerate}
\end{definition}

\begin{remark}[The list monads of sets and of spans~\lv{2}]\label{rem:lists}
The list monad of spans is the list monad of sets with $\times$ replaced by $\ltimes$, which puts each entry over the previous ones. Its free monoid is $(\cat M^{*},\inj_0,\lcat)$, whose unit $\inj_0$ is the injection of the length~$0$ and whose multiplication restricts $\lcat$ to $\cat M^{*}\ltimes\cat M^{*}$, and so a list $(B\mid\,)$ of length~$0$ has no family and is the span from $B$ to $B$ with identity legs.
\begin{center}\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{6pt}\setlength{\abovetopsep}{3pt}
\begin{tabular}{@{}lll@{}}
\toprule
 & $\List$ on sets & $(-)^{*}$ on spans\\
\midrule
on & $(\Set,\times,1)$ & $(\HHs{\cat C},\ltimes,\spn1{\cat C}1)$\\
monad, unit, multiplication & $\List$, length 1, concatenate & $(-)^{*}$, $\inj_1$, $\lcat$\\
free monoid & $(\List(M),[\,],\lcat)$ & $(\cat M^{*},\inj_0,\lcat)$\\
its unit, at $n=0$ & $[\,]\colon1=M^0\to\List(M)$ & $\inj_0\colon\spn1{\cat C}1=\cat M^{\ltimes0}\to\cat M^{*}$\\
algebras & $\EM(\List)\cong\Mon(\Set,\times)$ & $\EM((-)^{*})\cong\Mon(\HHs{\cat C},\ltimes)$\\
\bottomrule
\end{tabular}
\end{center}
\end{remark}

\begin{figure}[tb]\centering
\begin{tikzpicture}[x=5.2mm,y=5.2mm,line width=0.6pt,
 lb/.style={font=\scriptsize,inner sep=1pt},
 bx/.style={draw,rectangle,inner sep=0pt,line width=0.6pt,fill=white,minimum height=3.4mm},
 mp/.style={->,thick,shorten <=1.5mm,shorten >=1.5mm}]
\begin{scope}[shift={(0,7)},scale=1.25]
 \foreach \j/\i/\x/\y in {0/0/0/0,0/1/1/0,0/2/2/0,0/3/3/0,1/0/0.5/0.866,1/1/1.5/0.866,1/2/2.5/0.866,2/0/1/1.732,3/0/1.5/2.598} \coordinate (P-\j-\i) at (\x,\y);
 \draw[spl] (P-0-0)--(P-1-0)--(P-0-1)--(P-1-1)--(P-0-2)--(P-1-2)--(P-0-3); \draw[spl] (P-1-0)--(P-2-0)--(P-1-1); \draw[spl] (P-2-0)--(P-3-0)--(P-1-2);
 \foreach \q in {P-1-0,P-1-1,P-1-2,P-2-0,P-3-0} \node[spap] at (\q) {}; \foreach \i in {0,...,3} \node[spft] at (P-0-\i) {};
 \node[lb,above=2pt] at (P-3-0) {$\cat M^{\ltimes2}\ltimes\cat M$};
\end{scope}
\begin{scope}[shift={(7,7)},scale=1.25]
 \spanpyr{3}{0.866}{0} \node[lb,above=2pt] at (P-3-0) {$\cat M^{\ltimes3}$};
\end{scope}
\begin{scope}[shift={(0,-0.5)},scale=1.25]
 \spantri{0}{2}{0.866}{0} \coordinate (A) at (T); \spantri{2}{1}{0.866}{0} \coordinate (R) at (T);
 \coordinate (Y) at (1.5,2.598); \draw[spl] (A)--(Y)--(R); \node[spap] at (Y) {};
 \node[lb,above=2pt] at (Y) {$\cat M\ltimes\cat M$};
\end{scope}
\begin{scope}[shift={(7,-0.5)},scale=1.25]
 \spantri{0}{3}{0.866}{0} \node[lb,above=2pt] at (T) {$\cat M$};
\end{scope}
\draw[mp] (4.4,8.2) -- node[above,lb]{$\lcat$} (6.7,8.2);
\draw[mp] (4.4,0.9) -- node[above,lb]{$a$} (6.7,0.9);
\draw[mp] (1.9,6.6) -- node[left,lb]{$a^{*}$} (1.9,3.6);
\draw[mp] (8.9,6.6) -- node[right,lb]{$a$} (8.9,3.6);
\begin{scope}[shift={(15,0)}]
\begin{scope}[shift={(0,7)}]
 \telband{-0.55}{2.95}{2.4}{0} \telband{-0.32}{1.32}{2.4}{0} \telband{2.06}{2.74}{2.4}{0}
 \foreach \x/\l in {0/P_0,1/P_1,2.4/P_2} {\draw (\x,2.6) -- (\x,0); \node[lb,above] at (\x,2.6) {$\l$};}
\end{scope}
\begin{scope}[shift={(7,7)}]
 \telband{-0.45}{2.45}{2.4}{0}
 \foreach \x/\l in {0/P_0,1/P_1,2/P_2} {\draw (\x,2.6) -- (\x,0); \node[lb,above] at (\x,2.6) {$\l$};}
\end{scope}
\begin{scope}[shift={(0,0)}]
 \telband{-0.55}{2.95}{2.7}{0} \telband{-0.32}{1.32}{2.7}{1.83} \telband{2.06}{2.74}{2.7}{1.83}
 \node[bx,minimum width=8.5mm] (b) at (0.5,1.5) {$\scriptstyle a$};
 \node[bx,minimum width=3.6mm] (b2) at (2.4,1.5) {$\scriptstyle a$};
 \draw (0,2.9) -- (0,1.5 |- b.north); \draw (1,2.9) -- (1,1.5 |- b.north); \draw (b.south) -- (0.5,0);
 \draw (2.4,2.9) -- (b2.north); \draw (b2.south) -- (2.4,0);
 \foreach \x/\l in {0/P_0,1/P_1,2.4/P_2} \node[lb,above] at (\x,2.9) {$\l$};
\end{scope}
\begin{scope}[shift={(7,0)}]
 \telband{-0.3}{2.3}{2.7}{1.83}
 \node[bx,minimum width=13.5mm] (b) at (1,1.5) {$\scriptstyle a$};
 \foreach \x/\l in {0/P_0,1/P_1,2/P_2} {\draw (\x,2.9) -- (\x,1.5 |- b.north); \node[lb,above] at (\x,2.9) {$\l$};}
 \draw (b.south) -- (1,0);
\end{scope}
\draw[mp] (3.4,8.2) -- node[above,lb]{$\lcat$} (6.6,8.2);
\draw[mp] (3.4,1.2) -- node[above,lb]{$a$} (6.6,1.2);
\draw[mp] (1.2,6.0) -- node[left,lb]{$a^{*}$} (1.2,3.9);
\draw[mp] (8,6.0) -- node[right,lb]{$a$} (8,3.9);
\end{scope}
\end{tikzpicture}
\caption{\lv{2} Concatenating and composing for an algebra $(\cat M,a)$ of $(-)^{*}$, as pasting diagrams in $\CAT$ (left) and stripe diagrams (right, Table~\ref{tab:diag}). From the summand $\cat M^{\ltimes2}\ltimes\cat M$ of $\cat M^{**}$, $\lcat$ concatenates before $a$ composes, and $a^{*}$ composes the blocks first.}\label{fig:stack}
\end{figure}

\begin{corollary}[Algebras of the list monad~\lv{2}]\label{cor:alg}
An algebra $(\cat M,a)$ of $(-)^{*}$ is a 1-cell $a\colon\cat M^{*}\to\cat M$ of $\HHs{\cat C}$ with the unit law $\inj_1\sq a=\id$ and the multiplication law $\lcat\sq a=a^{*}\sq a$. The algebras of $(-)^{*}$ are the monoids $(\cat M,\eta,\mu)$ in $(\HHs{\cat C},\ltimes)$, and hence the strict double categories with tight category $\cat C$ whose source is a fibration. In fact, the 2-category $\EM((-)^{*})$ of algebras, maps of algebras and compatible 2-cells is isomorphic to the 2-category $\Mon(\HHs{\cat C},\ltimes)$ of Proposition~\ref{prop:monad}. Along the coproduct injections $\inj_n\colon\cat M^{\ltimes n}\to\cat M^{*}$, an algebra and its monoid correspond by
\begin{equation}\label{eq:algsd}
\underset{\scriptstyle \inj_0\sq a}{\sdboxzero}\ =\ \underset{\scriptstyle \eta}{\sdunit}\ ,\qquad
\underset{\scriptstyle \inj_1\sq a}{\sdboxone}\ =\ \underset{\scriptstyle \id}{\sdwire{P}}\ ,\qquad
\underset{\scriptstyle \inj_2\sq a}{\sdboxtwo}\ =\ \underset{\scriptstyle \mu}{\sdmul}\ ,
\end{equation}
and $\inj_n\sq a=(\cat M^{\ltimes(n-2)}\ltimes\mu)\sq\cdots\sq(\cat M\ltimes\mu)\sq\mu$ for $n\ge3$, as Figure~\ref{fig:stack} draws for $n=3$.
\end{corollary}
\begin{proof}
By Beck's theorem the forgetful 2-functor $\Mon(\HHs{\cat C},\ltimes)\to\HHs{\cat C}$ is strictly monadic, since a split fork stays split after $\ltimes$ in each variable~\cite[Thm.~VI.7.1]{ML98}. The comparison 2-functor $\Mon(\HHs{\cat C},\ltimes)\to\EM((-)^{*})$ of Beck's theorem sends a monoid $(\cat M,\eta,\mu)$ to $(\cat M,a)$ with $\inj_n\sq a$ its $n$-fold multiplication, as for unbiased monoidal categories~\cite[after Cor.~3.2.5]{Lei04}, and its inverse restricts $a$ along $\inj_0$ and $\inj_2$. Figure~\ref{fig:stack} draws the multiplication law $\lcat\sq a=a^{*}\sq a$ on the summand $\cat M^{\ltimes2}\ltimes\cat M$ of $\cat M^{**}$.
\end{proof}

\subsection{The triangle}\label{sec:grtel}

\begin{definition}[Lists~\lv{0}]\label{def:tele}
Let $\cat N$ be a contextad. A \emph{list} of length $n$ at $B$ is a list $(B\mid F_0,\dots,F_{n-1})$ of $\cat N$ in the sense of Definition~\ref{def:tuples}(ii), whose entries are families $F_i$ at the bases $B^{(0)}:=B$ and $B^{(i+1)}:=B^{(i)}\odot F_i$. A morphism of lists is a list of morphisms $(u_i,\tau_i)\colon G_i\to F_i$ with $u_{i+1}:=\odot(u_i,\tau_i)$, and $\cat N^{*}$ is the span of lists, whose fibre $\cat N^{*}_B$ has the morphisms with $u_0=\id_B$.
\end{definition}

For $n\ge2$ let $\mu^{(n)}:=\Lin_{\cat N}^{n-2}(\mu)\sq\cdots\sq\Lin_{\cat N}(\mu)\sq\mu\colon\Lin_{\cat N}^n\Rightarrow\Lin_{\cat N}$, where $\Lin_{\cat N}^k(\mu)$ is the 2-functor $\Lin_{\cat N}^k$ applied to $\mu$. Moreover, let $\mu^{(0)}:=\eta$ and $\mu^{(1)}:=\id$. The $n$-fold composite of a list $T=(B\mid F_0,\dots,F_{n-1})$ is the family $\mathord{\otimes}^{(n)}(T):=F_0\otimes(F_1\otimes(\cdots\otimes F_{n-1}))$ at $B$, which is $\one_B$ for $n=0$ and $F_0$ for $n=1$.

\begin{theorem}[The triangle at level~2~\lvb{2}{1}]\label{thm:A}
Let $\cat N$ be a contextad on $\cat C$ whose families form a split fibration.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Grothendieck--list.} $\Lin_{\cat N^{*}}\cong\coprod_n\Lin_{\cat N}^n$ is the free monad on $\Lin_{\cat N}$. At $1$ it gives the lists: $\Lin_{\cat N}^n(1)\cong(\cat N^{\ltimes n})_{(-)}$ is the functor of lists of length $n$, and so $\mathrm{dom}\int_{\cat C}\Lin_{\cat N}^n(1)\cong\cat N^{\ltimes n}$ over $\cat C$. Moreover, the left leg of $\cat N^{*}$ is a split fibration over $\cat C$.
\item \emph{Grothendieck--contextad.} $\Lin$ sends the contextad to its pseudomonad $\Lin_{\cat N}$ of Proposition~\ref{prop:grmonad}, whose Kleisli construction on representables is $\Kl(\Lin_{\cat N})\simeq\coKl(\cat N)$ (Proposition~\ref{prop:twofaces}).
\item \emph{List--contextad.} $\coprod_n\mu^{(n)}$ runs from the free monad $\coprod_n\Lin_{\cat N}^n$ to the pseudomonad $\Lin_{\cat N}$, and its domain is $\Lin_{\cat N^{*}}$ by~(i). Since $\eta$ and $\mu$ are only pseudonatural, it is defined directly and not by the universal property of the free monad. At $1$ it sends a list to its $n$-fold composite, and its Grothendieck construction over $\cat C$ is a functor $\coprod_n\mathord{\otimes}^{(n)}\colon\cat N^{*}\to\cat N$ over $\cat C$ that is cartesian. Along $\inj_0$ and $\inj_2$ it restricts to the unit $\one_{(-)}$ and the comultiplication $\otimes$, and for a strict contextad it is the structure map of the algebra of $(-)^{*}$ in Corollary~\ref{cor:alg}.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Since the left leg of $\cat N$ is split, the left legs of all powers $\cat N^{\ltimes n}$ are split by Lemma~\ref{lem:tuples}(ii), and Proposition~\ref{prop:gext} gives $\Lin_{\cat N^{*}}\cong\coprod_n\Lin_{\cat N}^n$. The coproduct-preserving endo-2-functors with 2-natural transformations and modifications form a monoidal 2-category under composition, whose tensor preserves coproducts in each variable, and there $\coprod_n\Lin_{\cat N}^n$ is the free monad on $\Lin_{\cat N}$ by Proposition~\ref{prop:monad}. At $1$, $\Lin_{\cat N}(1)$ is the functor of fibres of $p$, and hence $\Lin_{\cat N}^n(1)$ is the functor of fibres of $\cat N^{\ltimes n}$, the lists of length $n$. The left leg of $\cat N^{*}$ is split by Lemma~\ref{lem:tuples}(ii), and so it is $\mathrm{dom}\int_{\cat C}\cat N^{*}_{(-)}$ by Lemma~\ref{lem:bc}. (ii) This is Propositions~\ref{prop:grmonad} and~\ref{prop:twofaces}. (iii) Part~(i) identifies $\coprod_n\Lin_{\cat N}^n$ with $\Lin_{\cat N^{*}}$. At $1$, $\mu_1$ is $\otimes$ by Proposition~\ref{prop:grmonad}(iv), and $\Lin_{\cat N}^k(\mu)$ applies it to the last two families of a list of length $k+2$. Hence $\mu^{(n)}_1$ composes the families from the right, and it is $\mathord{\otimes}^{(n)}$ on fibres. As a 1-cell $\Lin_{\cat N}^n(1)\Rightarrow\Lin_{\cat N}(1)$ of $[\cat C^{\op},\CAT]$ it is a pseudonatural transformation between functors of fibres. Its Grothendieck construction over $\cat C$ is therefore a functor $\cat N^{\ltimes n}\to\cat N$ over $\cat C$ that is cartesian by~(i) and Lemma~\ref{lem:bc}. At lengths $0$ and $2$, $\mu^{(0)}_1=\eta_1$ and $\mu^{(2)}_1=\mu_1$ are $\one_{(-)}$ and $\otimes$ by Proposition~\ref{prop:grmonad}(iv). For a strict contextad, $\one_{(-)}$ and $\otimes$ are the unit and multiplication of a monoid in spans, and $\coprod_n\mathord{\otimes}^{(n)}$ composes lists from the right as in~\eqref{eq:algsd}, and so it is the structure map of Corollary~\ref{cor:alg}.
\end{proof}

\section{Telescopes and double telescopes}\label{sec:examples}

\subsection{Families}\label{sec:families}\label{sec:arrows}

\begin{example}[The contextad of families~\lvb{0}{1}]\label{ex:split}
Let $\cat C=\sCat$, the category of small categories, and read the families column of Table~\ref{tab:levels}. A \emph{family} on $\cat B$ is an indexed category $F\colon\cat B^{\op}\to\Cat$ with the fibration $\int F\colon\cat B\odot F\to\cat B$, $\cat B\odot F:=\mathrm{dom}\int F$, whose objects are the pairs $(b,x)$ with $x\in F(b)$. Base change along $u\colon\cat A\to\cat B$ is precomposition, $u^*F:=u^{\op}\sq F$, and a morphism $(u,\tau)\colon(\cat A,G)\to(\cat B,F)$ of $\ICat$ is a pair of $u$ and $\tau\colon G\Rightarrow u^*F$, and so $p\colon\ICat\to\sCat$ is a split fibration with chosen lifts $(u,\id)$~\cite[Rem.~2.2]{MV20}, while $p=\int\sq\mathrm{cod}$ and $\odot=\int\sq\mathrm{dom}$ for $\int\colon\ICat\to\sCat^{\to}$. The unit family $\one_{\cat B}$ is terminal, and the dependent sum is $(F\wsemi G)(b)=\Sigma_{x\in F(b)}G(b,x)$. Its lists are the \emph{telescopes} of families. The counit $\varepsilon_{\cat B}$, the comultiplication $\delta_{F,G}$ and the coherence isomorphisms are the canonical isomorphisms of iterated Grothendieck constructions, which rebracket the pairs (Lemma~\ref{lem:int}). This is the contextad $(\spn{p}{\ICat}{\odot},\one,\wsemi)$ of families on $\sCat$, to which Theorem~\ref{thm:A} applies; its product is the white semicolon $\wsemi$, the dependent sum, its coKleisli double category is written $\coKl(\wsemi)$, and its loose composite $(F,f)\kcomp(G,g)=(F\wsemi f^*G,\ \delta\sq\odot(f,\id)\sq g)$ composes the families white and the functors black. Here $\ICat$ and its fibres are the underlying 1-categories of the 2-categories of~\cite{MV20}.
\end{example}

\begin{lemma}[Grothendieck constructions of families~\lv{0}]\label{lem:int}
Let $F$ be a family on a category $\cat B$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Base change.} For a functor $f\colon\cat E\to\cat B$, the image $\odot(f,\id)\colon\cat E\odot f^*F\to\cat B\odot F$ of the chosen lift sends $(e,x)$ to $(f(e),x)$. Then $(\int(f^*F),\ \odot(f,\id))$ is an isomorphism from $\cat E\odot f^*F$ onto the strict pullback of $f$ and $\int F$, and so $\int(f^*F)$ is a strict pullback of $\int F$ along $f$.
\item \emph{Fibrations compose.} For a family $G$ on $\cat B\odot F$, $\delta_{F,G}\colon\cat B\odot(F\wsemi G)\to(\cat B\odot F)\odot G$, which sends $(b,(x,y))$ to $((b,x),y)$, is an isomorphism of categories with $\delta_{F,G}\sq\int G\sq\int F=\int(F\wsemi G)$. Hence $\int(F\wsemi G)\cong\int G\sq\int F$.
\end{enumerate}
\end{lemma}
\begin{proof}
Both are the standard computations of the Grothendieck construction~\cite[Sec.~1.10]{Jac99}. (i) Both sides have the pairs $(e,x)$ with $x\in F(f(e))$ and the morphisms and constraints of $F$ whiskered by $f^{\op}$. (ii) Both sides have the triples $(b,x,y)$, and their morphisms differ by a composition constraint of $G$, which $\delta_{F,G}$ inserts while keeping $b$.
\end{proof}

\begin{remark}[Families as fibrations~\lvb{1}{0}]\label{rem:fib}
The Grothendieck construction represents families by fibrations, since $\int\colon\ICat\simeq\Fib$ is an equivalence over $\sCat$ onto the fibrations and the functors between them that are cartesian~\cite[Thm.~2.3]{MV20}. Under $\int$ a telescope $(\cat B\mid F_0,\dots,F_{n-1})$ becomes the tower of fibrations $\int F_i\colon\cat B^{(i+1)}\to\cat B^{(i)}$, and iterating Lemma~\ref{lem:int}(ii) turns its $n$-fold dependent sum into the composite of the tower, $\int(F_0\wsemi\cdots\wsemi F_{n-1})\cong\int F_{n-1}\sq\cdots\sq\int F_0$, a fibration by~\cite[Lemma~1.5.5]{Jac99}. For presheaves these are the telescopes of Palmgren and their collapse by $\Sigma$~\cite[Thms.~2.1, 3.2]{Pal16}. This is the special case of representing the families of a contextad by display maps (a class of maps closed under pullback), through a morphism of contextads into display maps~\cite[Ex.~3.21, Def.~4.25]{CM24}.
\end{remark}

\subsection{Doubly indexed categories in spans}\label{sec:dic}

This subsection collects the ingredients of the double case, and Section~\ref{sec:dblmain} builds from them the contextad of double telescopes.

Double categories with loose units $U_b$, double fibrations and $\DblFib(\dbl B)$ follow Definitions~\ref{def:dbl} and~\ref{def:dfib}, and $\Dbls$ is the category of small double categories and strict double functors. The families of a double fibration $\dbl E\to\dbl B$ take values in spans of categories, because its fibre $\dbl E_b$ at an object $b$ of $\dbl B$ is a category and its fibre $\dbl E_m$ at $m\colon b\lto b'$ is a category with functors to $\dbl E_b$ and $\dbl E_{b'}$ induced by $\src$ and $\tgt$. These spans live in the following double 2-category.

\begin{definition}[Double 2-category of spans~\lv{2}, {\cite[Def.~3.2, Constr.~3.6]{CLPS22}}]\label{def:span}
The double 2-category $\Span(\Cat)$ is the pseudo category in 2-categories with tight 2-category $\Cat$ and loose 2-category of 2-functors from the walking span $\{0\leftarrow s\rightarrow1\}$ to $\Cat$, whose source and target evaluate at $0$ and $1$, composed by strict pullback with the identity spans as units.
\end{definition}

\begin{definition}[Doubly indexed category in spans~\lv{0}, {\cite[Def.~3.12]{CLPS22}}]\label{def:ldp}
A \emph{doubly indexed category in spans} on $\dbl B$, or \emph{double family}, is a normalised lax double pseudofunctor $\dbl F\colon\dbl B^{\op}\to\Span(\Cat)$ with the following parts.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Tight part.} A pseudofunctor into $\Cat$ on the opposite of the tight category of $\dbl B$, with values $\dbl F(b)$ and $u^*\colon\dbl F(b')\to\dbl F(b)$ for $u\colon b\to b'$.
\item \emph{Loose part.} A pseudofunctor into the loose 2-category of $\Span(\Cat)$ on the opposite of the loose category of $\dbl B$, over the tight part, with values $\dbl F(b)\leftarrow\dbl F(m)\rightarrow\dbl F(b')$ for $m\colon b\lto b'$ and $\theta^*\colon\dbl F(m')\to\dbl F(m)$ for $\theta\colon m\to m'$.
\item \emph{Comparison maps.} $\Phi_{m,m'}\colon\dbl F(m)\times_{\dbl F(b')}\dbl F(m')\to\dbl F(m\sq m')$ for $m\colon b\lto b'$ and $m'\colon b'\lto b''$, and $\iota_b\colon\dbl F(b)\to\dbl F(U_b)$, $\Phi$ pseudonatural in cells and $\iota$ in tight morphisms.
\item \emph{Associativity.} An invertible modification $\alpha^{\dbl F}\colon(\Phi\times\id)\sq\Phi\Rrightarrow(\id\times\Phi)\sq\Phi\sq(\alpha^{\dbl B})^*$, subject to the axioms of Definition~\ref{def:ldpcoh}.
\end{enumerate}
\end{definition}
Double families on $\dbl B$ and the transformations of Definition~\ref{def:strans} whose modifications are invertible form a category $\Dbltwo(\dbl B^{\op},\Span(\Cat))$. When they take values in spans of sets, they recover the lax double presheaves of~\cite{Par11}.

Figure~\ref{fig:phi} draws the comparison map $\Phi_{m,m'}$, while $\iota_b$ fills the degenerate triangle at $b$ and $\alpha^{\dbl F}$ the tetrahedra.

\begin{figure}[htb]\centering
\begin{tikzpicture}[x=11mm,y=11mm,
 ap/.style={circle,fill=black,inner sep=0pt,minimum size=2.6pt},
 ft/.style={circle,fill=white,draw,line width=0.5pt,inner sep=0pt,minimum size=2.6pt},
 lb/.style={font=\scriptsize,inner sep=1pt},
 mp/.style={->,thick,shorten <=2.5mm,shorten >=2.5mm}]
\begin{scope}
 \coordinate (f0) at (0,0); \coordinate (f1) at (1,0); \coordinate (f2) at (2,0);
 \coordinate (a0) at (0.5,0.866); \coordinate (a1) at (1.5,0.866); \coordinate (c) at (1,1.732);
 \draw[spl] (f0)--(a0)--(f1)--(a1)--(f2); \draw[spl] (a0)--(c)--(a1);
 \foreach \q in {a0,a1,c} \node[ap] at (\q) {}; \foreach \q in {f0,f1,f2} \node[ft] at (\q) {};
 \node[lb,left=2pt] at (a0) {$\dbl F(m)$}; \node[lb,right=2pt] at (a1) {$\dbl F(m')$}; \node[lb,above=2pt] at (c) {$\dbl F(m)\times_{\dbl F(b')}\dbl F(m')$};
 \foreach \q/\l in {f0/\dbl F(b),f1/\dbl F(b'),f2/\dbl F(b'')} \node[lb,below=2pt] at (\q) {$\l$};
\end{scope}
\draw[mp] (2.4,0.8)--node[lb,above=1pt]{$\Phi_{m,m'}$}(3.8,0.8);
\begin{scope}[shift={(3.9,0)}]
 \coordinate (t) at (1,1.732); \draw[spl] (0,0)--(t)--(2,0); \node[ap] at (t) {}; \node[ft] at (0,0) {}; \node[ft] at (2,0) {};
 \node[lb,above=2pt] at (t) {$\dbl F(m\sq m')$}; \node[lb,below=2pt] at (0,0) {$\dbl F(b)$}; \node[lb,below=2pt] at (2,0) {$\dbl F(b'')$};
\end{scope}
\begin{scope}[shift={(8.1,1.75)},x=5mm,y=5mm,line width=0.8pt]
 \coordinate (m) at (1,-1.6);
 \draw (0,0) to[out=-90,in=120] (m); \draw (2,0) to[out=-90,in=60] (m);
 \node[circle,fill=black,inner sep=0pt,minimum size=4.2pt] at (m) {}; \draw (m) -- (1,-3.2);
 \node[lb,above] at (0,0) {$\dbl F(m)$}; \node[lb,above] at (2,0) {$\dbl F(m')$};
 \node[lb,anchor=north west] at (1.2,-1.5) {$\Phi_{m,m'}$}; \node[lb,below] at (1,-3.2) {$\dbl F(m\sq m')$};
\end{scope}
\end{tikzpicture}
\caption{\lv{0} The comparison map of a double family for $m\colon b\protect\lto b'$ and $m'\colon b'\protect\lto b''$, as a pasting diagram of spans in $\CAT$ and as a string diagram of spans of categories.}\label{fig:phi}
\end{figure}

By~\cite[Prop.~3.35, Cor.~3.44]{CLPS22} a double family is a pseudo monoid in spans of indexed categories whose multiplication has the comparison maps $\Phi$ as its apex, and such a pseudo monoid is a pseudo category in indexed categories with 2-natural source and target. In this description the laxness of $\Phi$ lies in the 1-cells of indexed categories rather than in the internal structure, because these 1-cells are pseudonatural transformations with non-invertible components. Although Myers' doubly indexed categories~\cite[Def.~4.3.0.1]{Mye23} are covariant and take values in profunctors, two-sided categories of elements turn them into double families.

The double Grothendieck construction is an equivalence $\bbint\colon\Dbltwo(\dbl B^{\op},\Span(\Cat))\simeq\DblFib(\dbl B)$, which takes $\dbl F$ to the double fibration $\bbint\dbl F\colon\dbl B\odot\dbl F\to\dbl B$ from its total double category $\dbl B\odot\dbl F:=\mathrm{dom}\bbint\dbl F$, with the following parts.

\begin{construction}[Double Grothendieck construction~\lvb{0}{1}, {\cite[Thm.~3.45, 3.51]{CLPS22}}]\label{cons:gr}
Let $\dbl F$ and $\dbl G$ be double families on $\dbl B$. Then $\dbl B\odot\dbl F$ has parts (i) and (ii), $\bbint\dbl F$ takes first components, and a transformation $\tau\colon\dbl F\Rightarrow\dbl G$ with invertible modifications gives the pseudo double functor $\bbint\tau$ of part (iii).
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Tight and loose categories.} The Grothendieck constructions of the tight and loose parts of $\dbl F$: objects $(b,x)$ with $x\in\dbl F(b)$ and tight morphisms $(u,\bar u)\colon(b,x)\to(b',y)$ with $\bar u\colon x\to u^*y$, loose morphisms $(m,\bar m)$ with $\bar m\in\dbl F(m)$ and cells $(\theta,\bar\theta)\colon(m,\bar m)\to(m',\bar m')$ with $\bar\theta\colon\bar m\to\theta^*\bar m'$.
\item \emph{Loose structure.} $(m,\bar m)\sq(m',\bar m')=\bigl(m\sq m',\ \Phi(\bar m,\bar m')\bigr)$, $U_{(b,x)}=\bigl(U_b,\ \iota_b(x)\bigr)$, and the associators $(\alpha^{\dbl B},\alpha^{\dbl F})$.
\item \emph{Transformations.} $\bbint\tau\colon\dbl B\odot\dbl F\to\dbl B\odot\dbl G$ lies over $\dbl B$, since it is the identity on first components and $\tau$ on second components,
\begin{equation}\label{eq:Eltau}
\begin{aligned}
&\textstyle\bbint\tau(b,x)=(b,\tau_b(x)),\qquad\bbint\tau(u,\bar u)=\bigl(u,\tau_b(\bar u)\sq\tau_u\bigr),\\
&\textstyle\bbint\tau(m,\bar m)=(m,\tau_m(\bar m)),\qquad\bbint\tau(\theta,\bar\theta)=\bigl(\theta,\tau_m(\bar\theta)\sq\tau_\theta\bigr).
\end{aligned}
\end{equation}
\end{enumerate}
\end{construction}

\subsection{The contextad of double telescopes}\label{sec:dblmain}\label{sec:depsum}

The double families on $\dbl B$ with the strict transformations of Definition~\ref{def:strans} form the fibre $\DblICat_{\dbl B}:=\Dbltwo_{\mathrm s}(\dbl B^{\op},\Span(\Cat))$. Precomposition $\dbl U^*\dbl F:=\dbl U^{\op}\sq\dbl F$ with a strict $\dbl U\colon\dbl A\to\dbl B$ reindexes them, and it is strictly functorial in $\dbl U$. Hence their Grothendieck construction
\[\DblICat:=\mathrm{dom}\textstyle\int_{\Dbls}\Dbltwo_{\mathrm s}((-)^{\op},\Span(\Cat))\]
over $\Dbls$ has a split fibration $p$ to $\Dbls$, with base change $\dbl U^*$. A morphism $(\dbl U,\tau)\colon(\dbl A,\dbl G)\to(\dbl B,\dbl F)$ of $\DblICat$ consists of $\dbl U$ and a strict $\tau\colon\dbl G\Rightarrow\dbl U^*\dbl F$, and it determines the strict double functor
\begin{equation}\label{eq:Kk}
\odot(\dbl U,\tau):=(\textstyle\bbint\tau)\sq\odot(\dbl U,\id)\colon\dbl A\odot\dbl G\to\dbl B\odot\dbl F,
\end{equation}
which composes $\bbint\tau$ of Construction~\ref{cons:gr}(iii) with the strict double functor $\odot(\dbl U,\id)\colon\dbl A\odot\dbl U^*\dbl F\to\dbl B\odot\dbl F$, the image of the chosen lift, that is $\dbl U$ on first components and the identity on second components.

A dependent sum restricts a double family $\dbl G$ on $\dbl B\odot\dbl F$ to the fibres of $\bbint\dbl F$. For an object $b$ of $\dbl B$, $\dbl G(b,-)$ restricts the tight part of $\dbl G$ along the inclusion of $\dbl F(b)$ into the tight category of $\dbl B\odot\dbl F$. Likewise, for $m\colon b\lto b'$, $\dbl G(m,-)$ restricts the apices of the loose part of $\dbl G$ along the inclusion of $\dbl F(m)$ into the loose category. The objects of their Grothendieck constructions $\Sigma_{x\in\dbl F(b)}\dbl G(b,x)$ and $\Sigma_{\bar m\in\dbl F(m)}\dbl G(m,\bar m)$ are the pairs $(x,y)$ of $x\in\dbl F(b)$ and $y\in\dbl G(b,x)$ and the pairs $(\bar m,\bar y)$ of $\bar m\in\dbl F(m)$ and $\bar y\in\dbl G(m,\bar m)$.

\begin{theorem}[The contextad of double telescopes~\lvb{0}{2}]\label{thm:bridge}
The double families form a contextad $(\spn{p}{\DblICat}{\odot},\one,\wsemi)$ on $\Dbls$, the \emph{contextad of double telescopes}, which has the following parts.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Action.} $\dbl B\odot\dbl F:=\mathrm{dom}\bbint\dbl F$ on objects and~\eqref{eq:Kk} on morphisms.
\item \emph{Unit families.} $\one_{\dbl B}$ is the terminal double family, whose values are the terminal category and whose comparison maps are identities, and $\varepsilon_{\dbl B}:=\bbint\one_{\dbl B}\colon\dbl B\odot\one_{\dbl B}\to\dbl B$ is invertible.
\item \emph{Dependent sums.} For $\dbl F$ on $\dbl B$ and $\dbl G$ on $\dbl B\odot\dbl F$, the double family $\dbl F\wsemi\dbl G$ on $\dbl B$ has the values and comparison maps
\begin{equation}\label{eq:flat}
\begin{aligned}
&(\dbl F\wsemi\dbl G)(b):=\Sigma_{x\in\dbl F(b)}\dbl G(b,x),\qquad (\dbl F\wsemi\dbl G)(m):=\Sigma_{\bar m\in\dbl F(m)}\dbl G(m,\bar m),\\
&\Phi^{\dbl F\wsemi\dbl G}:=(\Phi^{\dbl F},\Phi^{\dbl G}),\qquad\iota^{\dbl F\wsemi\dbl G}:=(\iota^{\dbl F},\iota^{\dbl G}),\qquad\alpha^{\dbl F\wsemi\dbl G}:=(\alpha^{\dbl F},\alpha^{\dbl G}).
\end{aligned}
\end{equation}
Its legs, reindexing and constraints are those of $\dbl F$ on first components and those of $\dbl G$ along the chosen lifts $(u,\id)$ and $(\theta,\id)$ of $\bbint\dbl F$ on second components. Thus $\Phi^{\dbl F\wsemi\dbl G}$ sends a composable pair of $(\bar m,\bar y)$ and $(\bar m',\bar y')$ to $\bigl(\Phi^{\dbl F}(\bar m,\bar m'),\ \Phi^{\dbl G}(\bar y,\bar y')\bigr)$, where $\Phi^{\dbl G}$ is taken at $(m,\bar m)$ and $(m',\bar m')$.
\item \emph{Comultiplication.} $\delta_{\dbl F,\dbl G}\colon\dbl B\odot(\dbl F\wsemi\dbl G)\to(\dbl B\odot\dbl F)\odot\dbl G$ is the invertible strict double functor that rebrackets the triples $(b,x,y)$ into the pairs $((b,x),y)$, and likewise on tight morphisms, loose morphisms and cells.
\item \emph{Coherence.} $\lambda\colon\one_{\dbl B}\wsemi\varepsilon_{\dbl B}^*\dbl F\cong\dbl F$, $\rho\colon\dbl F\wsemi\one_{\dbl B\odot\dbl F}\cong\dbl F$ and $\alpha\colon\dbl F\wsemi(\dbl G\wsemi\dbl H)\cong(\dbl F\wsemi\dbl G)\wsemi\delta_{\dbl F,\dbl G}^*\dbl H$ are the canonical isomorphisms of iterated Grothendieck constructions, which drop the entries of terminal families and rebracket tuples.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Families.} $p$ is a split fibration over $\Dbls$, because precomposition is strictly functorial. \emph{Action.} The composite of $(\dbl U,\tau)$ and $(\dbl V,\tau')$ in $\DblICat$ is $\bigl(\dbl U\sq\dbl V,\ \tau\sq\dbl U^*\tau'\bigr)$, and by~\eqref{eq:Kk} and~\eqref{eq:Eltau} its image and $\odot(\dbl U,\tau)\sq\odot(\dbl V,\tau')$ agree on objects, $(d,x)\mapsto\bigl(\dbl V(\dbl U(d)),\ \tau'_{\dbl U(d)}(\tau_d(x))\bigr)$, and likewise on morphisms, loose morphisms and cells, since whiskering along strict double functors is functorial. \emph{Dependent sums are double families.} The tight and loose parts of $\dbl F\wsemi\dbl G$ are pseudofunctors, because they are Grothendieck constructions of restrictions of the tight and loose parts of $\dbl G$ and reindex along chosen lifts. By Construction~\ref{cons:gr}(ii) the loose composite of $(m,\bar m)$ and $(m',\bar m')$ in $\dbl B\odot\dbl F$ is $\bigl(m\sq m',\ \Phi^{\dbl F}(\bar m,\bar m')\bigr)$, and so $\Phi^{\dbl G}(\bar y,\bar y')$ lies in $\dbl G\bigl(m\sq m',\Phi^{\dbl F}(\bar m,\bar m')\bigr)$. Hence $\Phi^{\dbl F\wsemi\dbl G}$ lands in $(\dbl F\wsemi\dbl G)(m\sq m')$, and likewise $\iota^{\dbl F\wsemi\dbl G}$ lands over the loose unit $(U_b,\iota_b(x))$ of $\dbl B\odot\dbl F$. By Construction~\ref{cons:gr}(ii), $\alpha^{\dbl G}$ lies over the associator of $\dbl B\odot\dbl F$, whose second component is $\alpha^{\dbl F}$. Hence $\alpha^{\dbl F\wsemi\dbl G}$ is well typed, and it satisfies the axioms of Definition~\ref{def:ldpcoh} componentwise because $\alpha^{\dbl F}$ and $\alpha^{\dbl G}$ do. \emph{Counit.} $\one_{(-)}$ is cartesian and keeps the chosen lifts on the nose, since $\dbl U^*\one_{\dbl B}=\one_{\dbl A}$, and $\varepsilon$ is natural because~\eqref{eq:Kk} is $\dbl U$ on first components. \emph{Comultiplication.} The functor $\wsemi$ acts on morphisms componentwise, and it is cartesian and keeps the chosen lifts on the nose because both $\dbl U^*(\dbl F\wsemi\dbl G)$ and $\dbl U^*\dbl F\wsemi\odot(\dbl U,\id)^*\dbl G$ have the same pairs and the same comparison maps by~\eqref{eq:flat}. By Construction~\ref{cons:gr}(ii) the loose composites in $\dbl B\odot(\dbl F\wsemi\dbl G)$ and in $(\dbl B\odot\dbl F)\odot\dbl G$ are $\bigl(m\sq m',(\Phi^{\dbl F}(\bar m,\bar m'),\Phi^{\dbl G}(\bar y,\bar y'))\bigr)$ and $\bigl((m\sq m',\Phi^{\dbl F}(\bar m,\bar m')),\Phi^{\dbl G}(\bar y,\bar y')\bigr)$, and the same holds for units, associators and the composition of tight morphisms, which is the canonical isomorphism of iterated Grothendieck constructions of Lemma~\ref{lem:int}(ii). Hence $\delta$ is an invertible strict double functor, and it is natural because $\odot$ and $\wsemi$ act componentwise. \emph{Coherence and axioms.} $\lambda$, $\rho$ and $\alpha$ are strict transformations that keep the entries of tuples, natural including the chosen lifts, and each axiom of a contextad equates two composites of $\varepsilon$, $\delta$, $\lambda$, $\rho$ and $\alpha$, which only drop entries of terminal families or rebracket tuples, and so both sides send a tuple to the same tuple.
\end{proof}

\begin{definition}[Double telescopes~\lv{0}]\label{def:dbltel}
A \emph{double telescope} $(\dbl B\mid\dbl F_0,\dots,\dbl F_{n-1})$ is a list of the span of double families (Definition~\ref{def:tele}), that is, an object of $\DblICat^{*}$, the list monad on $\HHs{\Dbls}$ applied to that span. Its entries $\dbl F_k$ are double families on $\dbl B^{(k)}$, where $\dbl B^{(0)}:=\dbl B$ and $\dbl B^{(k+1)}:=\dbl B^{(k)}\odot\dbl F_k$, joined by the double fibrations $\bbint\dbl F_k\colon\dbl B^{(k+1)}\to\dbl B^{(k)}$,
\begin{equation}\label{eq:dbltel}
\begin{tikzcd}[column sep=large,row sep=large]
\dbl B^{(n)} \arrow[r, "\bbint\dbl F_{n-1}"] & \dbl B^{(n-1)} \arrow[r, "\bbint\dbl F_{n-2}"] \arrow[drrr, dashed, start anchor=south, "\dbl F_{n-1}"'] & \cdots \arrow[r, "\bbint\dbl F_1"] & \dbl B^{(1)} \arrow[r, "\bbint\dbl F_0"] \arrow[dr, dashed, start anchor=south, "\dbl F_1"] & \dbl B^{(0)} \arrow[d, dashed, "\dbl F_0"] \\
& & & & \Span(\Cat)
\end{tikzcd}
\end{equation}
\end{definition}
The families of Theorem~\ref{thm:bridge} form a split fibration, and so Theorem~\ref{thm:A} applies to double telescopes: $\Lin_{\DblICat^{*}}$ is the free monad on $\Lin_{\DblICat}$, $\Kl(\Lin_{\DblICat})\simeq\coKl(\wsemi)$, and $\coprod_n\wsemiord^{(n)}$ sends a double telescope to its $n$-fold dependent sum.

By induction on $n$, \eqref{eq:flat} also computes the $n$-fold dependent sum of a double telescope $(\dbl B\mid\dbl F_0,\dots,\dbl F_{n-1})$: up to the canonical isomorphisms of iterated Grothendieck constructions, the objects of $(\dbl F_0\wsemi\cdots\wsemi\dbl F_{n-1})(m)$ for $m\colon b\lto b'$ are the tuples $(\bar m_0,\dots,\bar m_{n-1})$ with $\bar m_k\in\dbl F_k(m,\bar m_0,\dots,\bar m_{k-1})$, and its comparison maps act componentwise, as on objects.

\subsection{Contextful arrows of double telescopes}\label{sec:dblarrows}

In the coKleisli double category $\coKl(\wsemi)$ of the contextad of double telescopes (Definition~\ref{def:ctx}), the objects are double categories, the tight morphisms are strict double functors, and a loose morphism $(\dbl F,f)\colon\dbl B\lto\dbl B'$ is a strict double functor $f\colon\dbl B\odot\dbl F\to\dbl B'$ with parameters in a double family: a category $\dbl F(b)$ of parameters at an object $b$, a span $\dbl F(b)\leftarrow\dbl F(m)\rightarrow\dbl F(b')$ of parameters at $m\colon b\lto b'$, and $f\bigl(m\sq m',\Phi(\bar m,\bar m')\bigr)=f(m,\bar m)\sq f(m',\bar m')$.

For a double telescope $T=(\dbl B\mid\dbl F_0,\dots,\dbl F_{n-1})$, the \emph{$n$-fold comultiplication} $\delta^{(n)}_T\colon\dbl B\odot\wsemiord^{(n)}(T)\to\dbl B^{(n)}$ is the invertible strict double functor given by $\delta^{(0)}_T:=\varepsilon_{\dbl B}$, $\delta^{(1)}_T:=\id$ and $\delta^{(n)}_T:=\delta_{\dbl F_0,\wsemiord^{(n-1)}(T')}\sq\delta^{(n-1)}_{T'}$ for $n\ge2$, where $T'=(\dbl B\odot\dbl F_0\mid\dbl F_1,\dots,\dbl F_{n-1})$, which rebrackets tuples. The following corollary is the $n$-fold form of the composite of Definition~\ref{def:ctx}(iv)~\cite[Def.~3.17, (3.3.14)]{CM24}, and it holds on the nose because Theorem~\ref{thm:bridge} makes the cleavage split and lets $\wsemi$ keep the chosen lifts.

\begin{corollary}[Parameters of composites are double telescopes~\lvb{2}{0}]\label{cor:dblarrows}
Let $(\dbl F_k,f_k)\colon\dbl B_k\lto\dbl B_{k+1}$ for $0\le k<n$ be a path of loose morphisms of $\coKl(\wsemi)$. Put $g_0:=\id_{\dbl B_0}$, $\dbl B_0^{(0)}:=\dbl B_0$ and, for $0\le k<n$,
\[\dbl G_k:=g_k^*\dbl F_k,\qquad \dbl B_0^{(k+1)}:=\dbl B_0^{(k)}\odot\dbl G_k,\qquad g_{k+1}:=\odot(g_k,\id)\sq f_k\colon\dbl B_0^{(k+1)}\to\dbl B_{k+1}.\]
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Telescope.} $T:=(\dbl B_0\mid\dbl G_0,\dots,\dbl G_{n-1})$ is a double telescope with bases $\dbl B_0^{(k)}$. If every $f_k$ is an identity, it is $(\dbl B_0\mid\dbl F_0,\dots,\dbl F_{n-1})$, and so the double telescopes at $\dbl B_0$ are exactly the paths $\bigl((\dbl F_k,\id)\bigr)_k$ from $\dbl B_0$ whose right legs are identities~\eqref{eq:kleisli}.
\item \emph{Composite.} The right-bracketed composite $(\dbl F_0,f_0)\kcomp\bigl((\dbl F_1,f_1)\kcomp(\cdots\kcomp(\dbl F_{n-1},f_{n-1}))\bigr)$, the loose identity for $n=0$, equals $\bigl(\wsemiord^{(n)}(T),\ \delta^{(n)}_T\sq g_n\bigr)$, where $\wsemiord^{(n)}(T)=\dbl G_0\wsemi(\dbl G_1\wsemi(\cdots\wsemi\dbl G_{n-1}))$. Since $\varepsilon$, $\delta$ and $\alpha$ are not identities, other bracketings agree with it only up to the associators and unitors of $\coKl(\wsemi)$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) $\dbl G_k$ is a double family on $\dbl B_0^{(k)}$ (Definition~\ref{def:dbltel}). If every $f_k$ is an identity, then by induction $g_k$ is an identity, since the cleavage is split and $\odot$ is a functor, and so $\dbl G_k=\dbl F_k$. (ii) By induction on $n$; for $n=0$ the composite is $(\one_{\dbl B_0},\varepsilon_{\dbl B_0})$ with $\delta^{(0)}_T=\varepsilon_{\dbl B_0}$, and for $n=1$ it is $(\dbl F_0,f_0)=(\dbl G_0,g_1)$. For $n\ge2$ let $S$ be the double telescope at $\dbl B_1$, with bases $\dbl B_1^{(j)}$ and maps $g'_{k+1}$ ($1\le k<n$, $g'_1:=\id_{\dbl B_1}$), of the path $(\dbl F_k,f_k)_{1\le k<n}$, whose composite is $\bigl(\wsemiord^{(n-1)}(S),\delta^{(n-1)}_S\sq g'_n\bigr)$ by induction. Let $\ell_1:=f_0$ and $\ell_{k+1}:=\odot(\ell_k,\id)\colon\dbl B_0^{(k+1)}\to\dbl B_1^{(k)}$. Since base change is precomposition, $(\dbl U\sq\dbl V)^*\dbl F=\dbl U^*(\dbl V^*\dbl F)$, and induction on $k$ gives $g_{k+1}=\ell_{k+1}\sq g'_{k+1}$. Hence $T'=(\dbl B_0^{(1)}\mid\dbl G_1,\dots,\dbl G_{n-1})$ is the base change of $S$ along $f_0$, entry by entry along the chosen lifts (Lemma~\ref{lem:tuples}(ii)), and $\ell_n$ is the image of this chosen lift under the right leg. By Definition~\ref{def:ctx}(iv) the composite is $\bigl(\dbl F_0\wsemi f_0^*(\wsemiord^{(n-1)}(S)),\ \delta_{\dbl F_0,f_0^*(\wsemiord^{(n-1)}(S))}\sq\odot(f_0,\id)\sq\delta^{(n-1)}_S\sq g'_n\bigr)$. Since $\wsemi$ keeps the chosen lifts on the nose (proof of Theorem~\ref{thm:bridge}), $f_0^*(\wsemiord^{(n-1)}(S))=\wsemiord^{(n-1)}(T')$, and since $\delta$ is natural and $\wsemi$ sends pairs of chosen lifts to chosen lifts, $\odot(f_0,\id)\sq\delta^{(n-1)}_S=\delta^{(n-1)}_{T'}\sq\ell_n$. Hence the right leg is $\delta^{(n)}_T\sq\ell_n\sq g'_n=\delta^{(n)}_T\sq g_n$.
\end{proof}

\begin{example}[Constant parameters~\lvb{2}{0}]\label{ex:para}
A double category $\dbl P$ gives a double family on the terminal double category $1$, whose values are the tight category of $\dbl P$ and the span of $\src$ and $\tgt$ on its loose category, and whose comparison maps are its loose composition and units~\cite[Ex.~3.29]{CLPS22}, and $1\odot\dbl P\cong\dbl P$. Its base change $\mathord{!}^*\dbl P$ along the unique strict double functor $\mathord{!}\colon\dbl B\to1$ is the constant double family, and, with pairs as the product and the third equality by~\eqref{eq:flat},
\[\dbl B\odot\mathord{!}^*\dbl P=\dbl B\times\dbl P,\qquad\mathord{!}^*1=\one_{\dbl B},\qquad\mathord{!}^*\dbl P\wsemi\mathord{!}^*\dbl Q=\mathord{!}^*(\dbl P\times\dbl Q),\qquad\dbl U^*\mathord{!}^*\dbl Q=\mathord{!}^*\dbl Q.\]
Hence $(\dbl B,\dbl P)\mapsto(\dbl B,\mathord{!}^*\dbl P)$ is a strict morphism of contextads from the action of $(\Dbls,\times,1)$ on itself, whose contextful arrows form the Para construction~\cite[Def.~1.2, Ex.~3.19]{CM24}, to the contextad of double telescopes, and its lineator, unitor, multiplicator and cartesianator~\cite[Def.~4.25, Not.~4.28]{CM24} are these identities. It induces a pseudo double functor $\Para(\Dbls,\times)\to\coKl(\wsemi)$~\cite[(4.5.29)]{CM24}, the identity on objects and tight morphisms, which sends $(\dbl P,f\colon\dbl B\times\dbl P\to\dbl B')$ to $(\mathord{!}^*\dbl P,f)$ and whose comparison cells are identities by the last equality. A path of such loose morphisms has the constant double telescope $(\dbl B\mid\mathord{!}^*\dbl P_0,\dots,\mathord{!}^*\dbl P_{n-1})$, whose dependent sum is $\mathord{!}^*\bigl(\dbl P_0\times(\cdots\times\dbl P_{n-1})\bigr)$, whereas $(\mathord{!}^*\dbl P,f_0)$ followed by any $(\dbl F_1,f_1)$ has the double telescope $(\dbl B\mid\mathord{!}^*\dbl P,f_0^*\dbl F_1)$, whose second parameters depend on the first through $f_0$.
\end{example}

In the terms of~\cite[Sec.~7.1]{CM24} this contextad is a wreath around the double category of commutative squares of $\Dbls$~\cite[Sec.~1.3.1, 4.5]{CM24}, and its base is the category $\Dbls$, not one of the double categories $\dbl B$ as in~\cite[Def.~7.9]{CM24}. The double structure of $\coKl(\wsemi)$ thus lies in its objects, whereas the Ctx construction of a contextad on a double category~\cite[Def.~7.10]{CM24} and the Para construction of~\cite[Sec.~7]{Fem25}, whose parameters do not depend on one another, act on the objects and loose morphisms of one double category.

\subsection{Restricted double telescopes}\label{sec:virtual}

The double telescopes of a class of double families that is not closed under dependent sums do not collapse into the class, but they are still the sources of the cells of a virtual double category~\cite[Def.~2.1]{CS10}. A \emph{class} of double families is a full replete subcategory $\cat K\subseteq\DblICat$ that contains the terminal double families $\one_{\dbl B}$ and is closed under base change, $\dbl U^*\dbl F\in\cat K$ for $\dbl F\in\cat K$. Then $p$ restricts to a split fibration on $\cat K$, and a \emph{$\cat K$-double telescope} is an object of the span of lists $\cat K^{*}$, that is, a double telescope whose entries lie in $\cat K$.

\begin{proposition}[Restricted double telescopes~\lvb{0}{2}]\label{prop:virtual}
Let $\cat K$ be a class of double families, and let $\coKl_{\cat K}$ have the following parts.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Objects and tight morphisms.} Those of $\Dbls$.
\item \emph{Loose morphisms.} The contextful arrows $(\dbl F,f)\colon\dbl B\lto\dbl B'$ of Definition~\ref{def:ctx} with $\dbl F\in\cat K$ and $f$ invertible.
\item \emph{Cells.} For a path $(\dbl F_k,f_k)\colon\dbl B_k\lto\dbl B_{k+1}$, $0\le k<n$, let $T$ be its $\cat K$-double telescope and $g_n\colon\dbl B_0^{(n)}\to\dbl B_n$ its map of Corollary~\ref{cor:dblarrows}. A cell from the path to $(\dbl H,h)\colon\dbl B'\lto\dbl B''$ over $\dbl U\colon\dbl B_0\to\dbl B'$ and $\dbl V\colon\dbl B_n\to\dbl B''$ is a morphism $\theta\colon\wsemiord^{(n)}(T)\to\dbl H$ of $\DblICat$ above $\dbl U$ with $\odot(\theta)\sq h=\delta^{(n)}_T\sq g_n\sq\dbl V$.
\end{enumerate}
Then $\coKl_{\cat K}$ is a virtual double category whose paths with identity right legs are the $\cat K$-double telescopes, and the following are equivalent.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\cat K$ is closed under dependent sums.
\item Every path is the source of a cell whose tight boundaries are identities.
\item $\coKl_{\cat K}$ is representable~\cite[Def.~5.1, Thm.~5.2]{CS10}, that is, a pseudo double category whose loose units hold only up to the unitors, as for $\coKl(\wsemi)$.
\end{enumerate}
In that case the composite of a path is the composite of Corollary~\ref{cor:dblarrows}(ii).
\end{proposition}
\begin{proof}
Let $\dbl D:=\coKl_{\DblICat}$. Its loose morphisms are closed under the loose units and composites of $\coKl(\wsemi)$, because $\varepsilon$ and $\delta$ are invertible (Theorem~\ref{thm:bridge}) and, the cleavage being split, the chosen lift $(f,\id)$ above an invertible $f$ has the inverse $(f^{-1},\id)$. Hence $\dbl D$ is a pseudo double category whose loose units hold only up to the unitors, and so a virtual double category whose cells from a path are the cells from a chosen composite~\cite[Ex.~2.5]{CS10}, \cite[Sec.~5.1]{Lei04}. By Corollary~\ref{cor:dblarrows}(ii) the cells of (iii) are the cells from a composite of the path in $\dbl D$, and so $\coKl_{\cat K}$ is the full sub-virtual double category of $\dbl D$ on the loose morphisms with families in $\cat K$. Base change keeps the entries of $T$ in $\cat K$, and by Corollary~\ref{cor:dblarrows}(i) the paths with identity right legs are the $\cat K$-double telescopes.

(a)$\Rightarrow$(c). By base change and (a), the loose morphisms of $\coKl_{\cat K}$ are closed under the composites and units of $\dbl D$, and so $\coKl_{\cat K}$ is a sub-pseudo double category of $\dbl D$ and is representable. (c)$\Rightarrow$(b). The opcartesian cells that exhibit composites have identity tight boundaries~\cite[Def.~5.1]{CS10}. (b)$\Rightarrow$(a). First, $\odot$ reflects isomorphisms in a fibre: if $\odot(\id,\tau)=\bbint\tau$ is invertible, then by~\eqref{eq:Eltau} each $\tau_b$ and $\tau_m$ is bijective on objects and, since the constraints of $\tau$ at the identities of $b$ and of $m$ are invertible, fully faithful, and their inverses form a strict transformation inverse to $\tau$. For $\dbl F\in\cat K$ on $\dbl B$ and $\dbl G\in\cat K$ on $\dbl B\odot\dbl F$, the path $(\dbl F,\id),(\dbl G,\id)$ has $\wsemiord^{(2)}(T)=\dbl F\wsemi\dbl G$, and a cell $(\id,\tau)$ with identity tight boundaries into some $(\dbl H,h)$ has $\bbint\tau\sq h=\delta_{\dbl F,\dbl G}$. Since $h$ and $\delta$ are invertible, so is $\tau$, and so $\dbl F\wsemi\dbl G\cong\dbl H$ lies in $\cat K$, which is replete.
\end{proof}

Invertible right legs are used only in (b)$\Rightarrow$(a), whose argument shows that every globular cell of $\dbl D$ is invertible, so that the equivalence is formal; (b)$\Rightarrow$(a) for arbitrary right legs is not settled here. A $\cat K$-double telescope that does not collapse into $\cat K$ thus has no cell with identity tight boundaries, only cells with other boundaries, such as projections onto its first entries. The pattern is that of discrete fibrations in a 2-category~\cite[Ex.~B.14]{CS10} and, for families, of display maps, which have strong sums when they are closed under composition~\cite[Ex.~3.20, 3.21]{CM24}.
\begin{example}[Bounded double coverings~\lv{0}]\label{ex:cover}
For $k\ge1$ let $\cat K_{\le k}$ consist of the double families whose values $\dbl F(b)$ and $\dbl F(m)$ are discrete categories with at most $k$ objects. It contains the terminal double families and is closed under base change, because $(\dbl U^*\dbl F)(b)=\dbl F(\dbl U(b))$. For $k\ge2$ it is not closed under dependent sums. Over the terminal double category $1$, with one object $\ast$, let $\dbl F$ be constant at a $k$-element set, with identity legs and reindexings, so that $1\odot\dbl F$ is the discrete double category on $k$ objects, and let $\dbl G:=(\bbint\dbl F)^*\dbl F$. Then $(\dbl F\wsemi\dbl G)(\ast)$ has $k^2>k$ elements. A cell $(\id,\tau)$ with identity tight boundaries from $(\dbl F,\id),(\dbl G,\id)$ to some $(\dbl H,h)$ would make $\bbint\tau\sq h=\delta_{\dbl F,\dbl G}$ injective on objects, whereas $\bbint\tau$ sends $k^2$ objects into at most $k$. So $\coKl_{\cat K_{\le k}}$ is not representable, and since the argument does not use that $h$ is invertible, the path has no such cell even for arbitrary right legs.
\end{example}

\section*{Acknowledgements}
Part of this work was presented at Categories in Tokyo on 3 November 2026. The author thanks Masayuki Hiyama for discussions.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\renewcommand{\thesection}{A}\setcounter{section}{1}\setcounter{theorem}{0}\setcounter{equation}{0}
\section*{Appendix}
\small

\subsection*{Conventions}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Double categories are pseudo and normalised (Definition~\ref{def:dbl}), and monoidal functors pseudo, unless called strict. Tight morphisms are vertical, and loose morphisms are horizontal and drawn $\lto$.
\item Composition and whiskering are diagrammatic and written $\sq$, and $f\sq g$ means $f$ then $g$. Arrows are $\to$ for morphisms and functors, $\Rightarrow$ for transformations and cells, and $\Rrightarrow$ for modifications. A transformation or a modification is named without indices, such as $\varepsilon$, and its components carry them, such as $\varepsilon_A$, unless the type determines them.
\item Definitions are written $:=$, equality on the nose $=$, isomorphisms $\cong$ and equivalences $\simeq$, and \emph{up to} names the isomorphisms meant.
\item Typefaces follow the levels (Table~\ref{tab:notation}), and levels \lv{n} and passages \lvb{m}{n} follow Table~\ref{tab:levels}, where $\int F$ is at level~0 and $\int_{\cat C}$ at level~1. A superscript names the owner ($\alpha^{\dbl F}$, $\kappa^k$), a prefix ${}^*$ base change and a suffix ${}^*$ lists, ${}^{(n)}$ an iterate and ${}^n$ a power, a bar a fibre part ($(u,\bar u)$) and a prime another of the same role.
\end{enumerate}

\subsection*{Notation}

{\setlength{\tabcolsep}{3pt}\setlength{\LTpre}{2pt}\setcounter{LTchunksize}{3}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{47mm}>{\raggedright\arraybackslash}p{80mm}>{\raggedright\arraybackslash}p{17mm}@{}}
\toprule
symbol & meaning & first use\\
\midrule
\endfirsthead
\endhead
\bottomrule
\endfoot
\bottomrule
\caption{Notation by kind, each in the order of first use.}\label{tab:notation}
\endlastfoot
\multicolumn{3}{@{}l}{\emph{(i) Composition and operators}}\\
$f\sq g$ & $f$ then $g$, at every level & Conv.~(b)\\
$\cat M\ltimes\cat R$ & composite of spans, a strict pullback & Def.~\ref{def:endospan}\\
$u^*F$ & base change along $u$ & Sec.~\ref{sec:emkl}\\
$F\otimes G$; $F\wsemi G$ & composite families; for families, the dependent sum & Def.~\ref{def:ctxd}; Ex.~\ref{ex:split}\\
$(F,f)\sq(G,g)$; $(F,f)\kcomp(G,g)$ & loose composite of contextful arrows; for families & Def.~\ref{def:ctx}; Ex.~\ref{ex:split}\\
$\cat M^{*}$, $k^{*}$, $\inj_n$, $\lcat$ & list monad: lists, 1-cells, injections, concatenation & Def.~\ref{def:telemonad}\\
\multicolumn{3}{@{}l}{\emph{(ii) Typefaces and categories, from the top level down}}\\
$\fSpan$; $\Cat$, $\CAT$ & 3-categories: fraktur capital; 2-categories: bold & Def.~\ref{def:endospan}\\
$\HH{\cat C}$, $\HHs{\cat C}$ & spans on $\cat C$; strict maps & Def.~\ref{def:endospan}\\
$\sCat$, $\Set$, $\Dbls$; $\cat C$, $\cat N$, $\cat B$ & 1-categories: named sans-serif, variables script & Tab.~\ref{tab:levels}\\
$\ICat$, $\DblICat$ & split fibrations of families and of double families & Tab.~\ref{tab:levels}\\
$\dbl B$, $\dbl F$, $\coKl(\cat N)$, $\Span(\Cat)$ & double categories, families and functors: blackboard & Def.~\ref{def:ctx}\\
\multicolumn{3}{@{}l}{\emph{(iii) Structures}}\\
$\spn{p}{\cat M}{\odot}$, $\spn1{\cat C}1$ & span with a fibred left leg, or $\cat M$; the unit span & Def.~\ref{def:endospan}\\
$(k,\varphi)$, $\tau$ & right-colax map, $\varphi\colon k\sq\odot'\Rightarrow\odot$; 2-cell & Def.~\ref{def:endospan}\\
$(\spn{p}{\cat N}{\odot},\one,\otimes)$, $\cat N$ & contextad, unit families $\one_A$ & Def.~\ref{def:ctxd}\\
$(F,f)$, $\theta$ & contextful arrow $A\lto B$, $f\colon A\odot F\to B$; cell & Def.~\ref{def:ctx}\\
$(B\mid F_0,\dots)$, $B^{(i)}$ & list and its bases; telescope for families & Def.~\ref{def:tuples}, \ref{def:tele}\\
$\int F$, $\bbint\dbl F$ & Grothendieck constructions from $\cat B\odot F$, $\dbl B\odot\dbl F$ & Ex.~\ref{ex:split}\\
$\dbl F$, $U_b$, $(\dbl B\mid\dbl F_0,\dots)$ & double family, loose unit, double telescope & Sec.~\ref{sec:dic}\\
\multicolumn{3}{@{}l}{\emph{(iv) Structure maps}}\\
$\kappa^k_u\colon u^*\sq k\Rightarrow k\sq u^*$ & comparison of $k$ with base change; likewise $\kappa^{\one}$, $\kappa^{\otimes}$ & Sec.~\ref{sec:emkl}\\
$\varepsilon\colon\one_{(-)}\sq\odot\Rightarrow\id_{\cat C}$, $\delta$ & counit; comultiplication $\otimes\sq\odot\Rightarrow\odot_{\cat N\ltimes\cat N}$ & Def.~\ref{def:ctxd}\\
$\lambda$, $\rho$, $\alpha$ & unitors, associator & Def.~\ref{def:ctxd}\\
$\Phi^{\dbl F}$, $\iota^{\dbl F}$, $\alpha^{\dbl F}$ & comparison maps into $\dbl F(m\sq m')$, $\dbl F(U_b)$, associator; also $\Phi$, $\iota$ of a pseudo double functor & Def.~\ref{def:ldp}\\
\multicolumn{3}{@{}l}{\emph{(v) Monads and monoids}}\\
$\Lin_{\cat N}$ & linear functor, $\Lin_{\cat N}(q)=\cat N\ltimes q$ for a split fibration $q$ & Constr.~\ref{cons:gext}\\
$\eta$, $\mu$, $\mu^{(n)}\colon\Lin_{\cat N}^n\Rightarrow\Lin_{\cat N}$ & pseudomonad, $n$-fold multiplication & Prop.~\ref{prop:grmonad}\\
$(\cat M,\eta,\mu)$, $a\colon\cat M^{*}\to\cat M$ & monoid in $\HHs{\cat C}$; algebra & Sec.~\ref{sec:fspan}\\
$\mathord{\otimes}^{(n)}\colon\cat N^{\ltimes n}\to\cat N$ & $n$-fold composite, $\mathord{\otimes}^{(0)}=\one_{(-)}$, $\mathord{\otimes}^{(2)}=\otimes$ & Sec.~\ref{sec:grtel}\\
\end{longtable}}

\subsection*{Diagram calculi}
\begin{table}[b]\centering\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{27mm}>{\raggedright\arraybackslash\hsize=.95\hsize}X>{\raggedright\arraybackslash\hsize=1.3\hsize}X>{\raggedright\arraybackslash\hsize=.75\hsize}X@{}}
\toprule
& Pasting diagram & Triangle picture in $\CAT$ & String diagram\\
\midrule
Lives in & $\cat C$, $\CAT$ or a 2-category & $\CAT$, over the source and target & $\HHs{\cat C}$\\
Span $\cat M$ & span $\cat C\xleftarrow{p}\cat M\xrightarrow{\odot}\cat C$ & apex with legs $p$, $\odot$, unfilled & wire\\
Composite $\cat M\ltimes\cat R$ & strict pullback~\eqref{eq:ltimes} & lattice of pullback squares~\eqref{eq:pyramid} & juxtaposition\\
1-cell $k$ & map of spans & arrow between pictures with the same source and target & box\\
Multiplication $\mu$ & map of spans from $\cat M\ltimes\cat M$ & arrow from a pyramid of two to one triangle & dot with two inputs\\
List monad $(-)^{*}$ & $\coprod_n\cat M^{\ltimes n}$ & a pyramid for each summand & shaded stripe\\
Used for & pullbacks and squares & spans, their composites and 2-cells & laws of monads and algebras\\
Justified by & \multicolumn{2}{l}{pasting theorem~\cite[Thm.~3.3.7]{JY21}} & Proposition~\ref{prop:sound}\\
\bottomrule
\end{tabularx}
\caption{\lvb{0}{2} The two kinds of diagram, where triangle pictures draw pasting diagrams of spans.}\label{tab:diag}
\end{table}

Table~\ref{tab:diag} matches the two kinds of diagram, and a dot with only an output wire is the unit $\eta$ of a monoid. In string diagrams $(-)^{*}$ is a shaded stripe around the wires it is applied to, as McCurdy drew monoidal functors~\cite[Sec.~3]{McC12}: $\lcat$ merges two nested stripes, $\inj_1$ and more generally $\inj_n$ open a stripe around $1$ or $n$ wires, the box of an algebra $a$ closes one, and the inner stripes of $\cat M^{**}$ are its blocks.

In triangle pictures objects are drawn in the base, never as dots of a triangle, and a vertical arrow between pictures with different sources and targets is a map of spans over functors between them.

\begin{proposition}[Soundness of the diagrams~\lv{2}]\label{prop:sound}
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{String diagrams.} A string diagram is read as the composite of its layers from top to bottom, where each layer is the $\ltimes$ of the boxes and wires at one height. In $\HHs{\cat C}$ any two layerings of a diagram give the same 1-cell up to the canonical isomorphisms of iterated pullbacks.
\item \emph{Stripes.} For a choice of lengths of the stripes, where each copy of a stripe nested in another has its own length, erasing the stripes repeats a box inside a stripe on each of its wires and reads $\lcat$ as concatenation. Two stripe diagrams with the same boundary then denote the same 1-cell of $\HHs{\cat C}$ when they agree after erasing the stripes for every choice of lengths.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) A layering is a linear extension of the order of the boxes along the wires, and two of them are joined by splitting and merging layers, by inserting and removing layers of wires alone, and by exchanges of adjacent boxes on disjoint wires. The first two leave the composite unchanged since $\ltimes$ is a functor, and each exchange is an equality $(k\ltimes\cat R)\sq(\cat M'\ltimes h)=k\ltimes h=(\cat M\ltimes h)\sq(k\ltimes\cat R')$ because $\ltimes$ is a 2-functor on $\HHs{\cat C}$ (Lemma~\ref{lem:monoidal}), and the canonical isomorphisms of iterated pullbacks are coherent. This is the planar case of the theorem of Joyal and Street~\cite[Thm.~1.2]{JS91}, \cite[Thm.~3.1]{Sel11}. (ii) Since $\ltimes$ preserves coproducts in each variable (Lemma~\ref{lem:monoidal}), a $\ltimes$ of iterated stars is the coproduct of the $\ltimes$-powers indexed by the lengths of the stripes, and a 1-cell out of it is determined by its restrictions along the injections, along which $k^{*}$ restricts to $k^{\ltimes n}$, $\lcat$ to the concatenation isomorphism of Lemma~\ref{lem:tuples}(i) and a stripe opened by $\inj_n$ to its summand. These restrictions are the diagrams of the statement, and (i) compares them.
\end{proof}

\subsection*{Fibrations}\label{sec:fibgloss}

A functor $p\colon\cat X\to\cat B$ is read as a family of categories indexed by $\cat B$, whose member at $b$ is the \emph{fibre} $\cat X_b$, and fibrations follow~\cite[Def.~2.2.1]{LR20}. A morphism $g\colon x\to y$ of $\cat X$ is \emph{cartesian} when every $h\colon z\to y$ with $p(h)=w\sq p(g)$ factors uniquely as $h=h'\sq g$ with $p(h')=w$. For $u\colon c\to p(y)$, a cartesian $g$ with $p(g)=u$ is a \emph{lift} of $u$ at $y$, unique up to a unique isomorphism in the fibre at $c$. $p$ is a \emph{fibration} when every such $u$ has a lift at $y$. A \emph{cleavage} chooses lifts $u^*y\to y$, which make reindexing $u^*\colon\cat X_b\to\cat X_c$ a functor. It is \emph{normal} when the lifts of identities are identities, and \emph{split} when moreover the lift of $v\sq u$ is the composite of those of $v$ and $u$, so that $(v\sq u)^*=u^*\sq v^*$. Any cartesian morphism differs from the chosen lift by an isomorphism above an identity~\cite[Sec.~2]{Str23}, and so a functor over $\cat B$ between cloven fibrations preserves cartesian morphisms exactly when its comparisons are invertible (Section~\ref{sec:emkl}).

\begin{lemma}[Composite fibrations~\lv{1}, {\cite[Lemma~1.5.5]{Jac99}}]\label{lem:comp}
For cloven fibrations $\cat X\xrightarrow{p}\cat D\xrightarrow{q}\cat B$, $p\sq q$ is a fibration with the composite cleavage, which is split if $p$ and $q$ are. A morphism $g$ of $\cat X$ is then $(p\sq q)$-cartesian if and only if $g$ is $p$-cartesian and $p(g)$ is $q$-cartesian.
\end{lemma}
\begin{lemma}[Pullback fibrations~\lv{1}, {\cite[Lemma~1.5.1]{Jac99}}]\label{lem:pb}
For a cloven fibration $p\colon\cat X\to\cat B$ and $u\colon\cat A\to\cat B$, $\cat A\times_{\cat B}\cat X\to\cat A$ is a fibration that is split if $p$ is, and its cartesian morphisms are the pairs $(w,g)$ with $g$ cartesian.
\end{lemma}

\subsection*{Double categories, double fibrations and double families}

\begin{definition}[Double category~\lv{0}, {\cite[Sec.~7.1]{GP99}}]\label{def:dbl}
A \emph{double category} $\dbl A=(\dbl A_0,\dbl A_1,\src,\tgt,-\sq-,U,\alpha)$ has a category $\dbl A_0$ of objects and tight morphisms, a category $\dbl A_1$ of loose morphisms and cells with $\src,\tgt\colon\dbl A_1\to\dbl A_0$, loose composition $-\sq-\colon\dbl A_1\times_{\dbl A_0}\dbl A_1\to\dbl A_1$ and units $U\colon\dbl A_0\to\dbl A_1$ over $\src$ and $\tgt$, and natural invertible associators $\alpha_{m,m',m''}\colon(m\sq m')\sq m''\cong m\sq(m'\sq m'')$ with identity boundaries, which satisfy the pentagon and are trivial at the strict units.
\end{definition}
A \emph{pseudo double functor} $\dbl U$ has tight and loose functors commuting with $\src$ and $\tgt$ and invertible comparison cells $\Phi_{m,m'}\colon\dbl U(m)\sq\dbl U(m')\Rightarrow\dbl U(m\sq m')$ for $m\colon b\lto b'$ and $m'\colon b'\lto b''$, and $\iota_b\colon U_{\dbl U(b)}\Rightarrow\dbl U(U_b)$, natural in cells and with identity tight boundaries~\cite[Sec.~7]{GP99}, and it is \emph{strict} when the comparison cells are identities.

\begin{definition}[Double fibration~\lv{0}, {\cite[Def.~2.25, Cor.~4.7]{CLPS22}}]\label{def:dfib}
A \emph{double fibration} is a strict double functor $\dbl E\to\dbl B$ whose tight and loose functors are fibrations with cleavages, whose lifts are its \emph{chosen lifts}, such that $\src$ and $\tgt$ preserve the cleavages and $U$ and loose composition preserve cartesian morphisms. The category $\DblFib(\dbl B)$\label{def:dblfib} has the double fibrations into $\dbl B$ as objects and the pseudo double functors over $\dbl B$ with cartesian tight and loose functors as morphisms~\cite[Def.~3.38]{CLPS22}.
\end{definition}

\begin{definition}[Strict transformations~\lv{0}]\label{def:strans}
A \emph{transformation} $\tau\colon\dbl F\Rightarrow\dbl G$ of double families on $\dbl B$ consists of pseudonatural transformations of the tight parts and, over these, of the loose parts, with components $\tau_b\colon\dbl F(b)\to\dbl G(b)$ and $\tau_m\colon\dbl F(m)\to\dbl G(m)$ and constraints $\tau_u\colon\tau_b(u^*y)\cong u^*(\tau_{b'}(y))$ for $u\colon b\to b'$ and $\tau_\theta\colon\tau_m(\theta^*\bar m')\cong\theta^*(\tau_{m'}(\bar m'))$ for $\theta\colon m\to m'$, and of modifications $\tau^\Phi$ and $\tau^\iota$ with components $\tau^\Phi_{m,m'}\colon(\tau_m\times\tau_{m'})\sq\Phi^{\dbl G}\Rightarrow\Phi^{\dbl F}\sq\tau_{m\sq m'}$ and $\tau^\iota_b\colon\tau_b\sq\iota^{\dbl G}\Rightarrow\iota^{\dbl F}\sq\tau_{U_b}$ subject to~\cite[Def.~3.20]{CLPS22}. It is \emph{strict} when $\tau^\Phi$ and $\tau^\iota$ are identities.
\end{definition}

\begin{definition}[Coherence of a double family~\lv{0}]\label{def:ldpcoh}
For a double family $\dbl F$ on $\dbl B$ (Definition~\ref{def:ldp}), $\alpha^{\dbl F}$ is taken for $\alpha^{\dbl B}$ and identity unitors and satisfies the pentagon and the unit coherence of~\cite[Def.~3.12]{CLPS22}. Hence $\Phi(\iota_b(x),\bar m)=\bar m=\Phi(\bar m,\iota_{b'}(y))$ for $\bar m\in\dbl F(m)$ over $x$ and $y$, and $\alpha^{\dbl F}$ is an identity at such arguments.
\end{definition}

\begin{multicols}{2}

\end{multicols}

\end{document}